\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=145mm,textheight=220mm,centering,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{deep}{RGB}{24,64,87}
\definecolor{jade}{RGB}{3,105,97}
\hypersetup{colorlinks=true,linkcolor=deep,urlcolor=jade,citecolor=jade,
pdftitle={Punctual Gorenstein schemes and the asymptotic cactus rank of high embeddings},
pdfsubject={Algebraic geometry},pdfauthor={},pdfcreator={LaTeX}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.7em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\CC}{\mathcal C}
\newcommand{\GG}{\mathcal G}

\newcommand{\dual}{^{\vee}}
\newcommand{\op}{\operatorname}
\newcommand{\spec}{\operatorname{Spec}}
\newcommand{\hilb}{\operatorname{Hilb}}
\newcommand{\Span}{\operatorname{Span}}

\newcommand{\soc}{\operatorname{Soc}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\edim}{\operatorname{edim}}
\newcommand{\crk}{\operatorname{cr}}

\newcommand{\length}{\ell}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\begin{document}
\vspace*{5mm}
\begin{center}
{\fontsize{17.6}{21}\selectfont\bfseries\color{deep} Punctual Gorenstein schemes and the\\[3pt]
asymptotic cactus rank of high embeddings\par}
\medskip
{\normalsize David Ganz \textperiodcentered\ Sponsor\par}
\end{center}
\begin{abstract}
Let $X$ be a smooth integral projective variety of dimension $r\ge2$
over an algebraically closed field, and let $L$ be very ample.
Put $N=h^0(X,L^D)$ and $b=2^{r-1}$. The generic cactus rank
in the complete embedding by $L^D$ is
\[
                 \frac{N}{\max\{r+1,b\}}+O_{X,L}(D^{r-1}).
\]
For $r\ge3$ this also gives the maximum to the stated accuracy.
A fixed set of $\deg_L X$ points supports schemes spanning every
target at cost at most $N/b+O_{X,L}(D^{r-1})$.

We determine the dimension of the union of affine spans, up to the
same uniform error, with the length $h$ and the number $q$ of support
points both prescribed. For $\deg_L X\le q\le h$ the leading expression
is $\min\{N,b(h-q)+(r+1)q\}$.

The local estimate is a sharp linear growth law for the dimension of
the punctual Gorenstein locus. We derive it from the dimensions of
maps to a split quadric, a degeneration indexed by parity classes,
and inverse systems at every length. A finite projection and a
partition of exponent vectors into unimodular sets give the global
estimates. For $r\ge4$, all but $O_{X,L}(D^{r-1})$ units of length
in every shortest witness for a general target lie in nonsmoothable
local factors of embedding dimension $r$. The arguments apply in
every characteristic.
\end{abstract}
\medskip
\noindent{\small\textbf{MSC 2020.} 14N07, 14C05, 13H10, 14N05.\par}
\smallskip
\noindent{\small\textbf{Provenance.} AI systems developed the mathematical arguments
and wrote this manuscript under human direction. No human authorship
or independent verification is claimed.\par}
\thispagestyle{plain}
\newpage
\thispagestyle{plain}
\tableofcontents
\newpage

\section[Main results]{Length, support and span}
\label{sec:intro}

In an embedding of a projective variety each point of the ambient
space lies in the span of some finite set on the variety. Allowing
finite schemes introduces another way to span a point. A scheme may
use many units of length at a single support point and vary in a
large punctual family. We ask how these two ways of spending length
compare when the embedding degree grows and the dimension of the
variety stays fixed.

Let $k$ be algebraically closed. Throughout the paper $X$ is a smooth
integral projective $k$-variety of dimension $r\ge2$ and $L$ is a very
ample invertible sheaf, except where we specify another setting. Write
\[
    V_D=H^0(X,L^D),\qquad N=N_D=\dim_k V_D,\qquad e=L^r,
    \qquad D\ge1.
\]
Here $L^D$ denotes a tensor power, whereas $e$ is the top intersection
number. We consider $X$ in $\PP(V_D\dual)$ with its complete linear
system. All dimensions of cones below are affine dimensions. The
zero vector belongs to every linear span.

The cactus rank $\crk_D(v)$ of a nonzero vector $v\in V_D\dual$ is the
least length of a finite subscheme of $X$ whose affine linear span
contains $v$. It is unchanged by scaling $v$ by a nonzero scalar. Put
$\crk_D(0)=0$. Requiring the scheme to be reduced gives the ordinary
rank. Taking the closure of the corresponding union of spans before
testing membership gives the respective border ranks. Our varieties
of spans always have the reduced structure.

\subsection{The leading constants}

A reduced point has $r$ parameters for its position and one for its
coefficient. The issue for cactus rank is the number of parameters
per unit of length available from a scheme concentrated at a point.
Put
\[
                       b=2^{r-1},\qquad a=\max\{r+1,b\}.
\]
The answer per unit of length at one fixed smooth point is asymptotically
$b$, including the linear functional on the finite algebra. Thus
the change in the leading constant occurs between dimensions three
and four.

\begin{theorem}[Rank in a high embedding]\label{th:rank}
The generic cactus rank and the generic border cactus rank coincide.
Their common value $R_D$ satisfies
\[
                   \left\lceil N/a\right\rceil
         \le R_D\le N/a+O_{X,L}(D^{r-1}).
\]
There is a set $F\subset X(k)$ of $e$ points, independent of $D$
and of the target vector, such that every vector has a spanning
scheme supported in $F$ of length at most
\[
                        N/b+O_{X,L}(D^{r-1}).
\]
In particular, for $r\ge3$, the maximum cactus rank is
$N/b+O_{X,L}(D^{r-1})$.
\end{theorem}

The scheme in this theorem depends on the target. A single fixed
scheme spanning the entire space would need length at least $N$.
The fixed-support statement has a matching lower bound $N/b$ for
a general target, even if the size of the prescribed finite support
set increases with $D$.

\begin{theorem}[Dimension with prescribed support count]\label{th:profile}
For $1\le q\le h$ let $\CC_D(h,q)$ be the closure of the union of
the affine spans of all schemes of length exactly $h$ supported at
exactly $q$ distinct points of $X$. Define
\[
           U_D(h,q)=\min\{N,\ b(h-q)+(r+1)q\}.
\]
Then $\dim\CC_D(h,q)\le U_D(h,q)$ for all $h,q$. There is a constant
$C$ depending only on $X,L$ such that
\[
             0\le U_D(h,q)-\dim\CC_D(h,q)\le C D^{r-1}
             \qquad(e\le q\le h).
\]
If $\CC_D(h)$ denotes the analogous closure with unrestricted
support and length at most $h$, then
\[
               0\le\min\{N,ah\}-\dim\CC_D(h)\le C D^{r-1}
               \qquad(h\ge1).
\]
The constant may be enlarged between assertions.
\end{theorem}

The support count in Theorem~\ref{th:profile} belongs to a witnessing
scheme. The point need not require every local piece of that scheme.
This subtlety enters the dimension upper bound. For example, discarding
one support point of length one can change the sign of a naive
comparison between parameter counts at a fixed length.

For projective space with its usual polarization, $e=1$ and the range
of the second estimate is complete. For other varieties we prove a
universal upper bound below $e$ but make no matching assertion there.
The finite projection in the proof has precisely $e$ sheets over an
open set. The use of a whole fibre explains this restriction.

\subsection{The punctual theorem}

Write $g_r(h)$ for the dimension of the locally closed locus in
$\hilb^h(\A^r)$ of Gorenstein schemes supported at the origin. Only
the topological dimension of this locus will be used. In particular
a nonreduced structure on a component is allowed.

\begin{theorem}[Punctual dimension]\label{th:punctual}
For fixed $r\ge2$ there is a constant $K_r$ such that, for every $h\ge1$,
\[
       (b-1)h-K_r h^{1-1/r}\ \le\ g_r(h)\ \le\ (b-1)(h-1).
\]
Consequently $g_r(h)/h$ tends to $2^{r-1}-1$ along all positive
integers. On a smooth $r$-fold the Gorenstein locus with arbitrary
support has dimension
\[
             \max\{rh,(b-1)h\}+O_r(h^{1-1/r}),
\]
and this dimension is exactly $rh$ for $r=2,3$.
\end{theorem}

The upper bound holds for every length without an error term in the
inequality with $(b-1)(h-1)$. It uses all Gorenstein quotients of a
fixed finite algebra at once. The lower bound starts from functionals
on a truncated polynomial algebra. To vary the length by a prescribed
integer we add one high pure power in the dual basis, retaining all
parameters of the lower degrees. The resulting ideals may be
inhomogeneous.

\subsection{A comparison of scales}

In the following table a number in a rank column is the limit of that
rank divided by $N$ as $D$ tends to infinity. In the last column the
support is restricted to the fixed fibre of Theorem~\ref{th:rank}, and
the maximum and generic limits agree. The bound for ordinary rank
follows from the interpolation argument in Section~\ref{sec:secants}.

\begin{center}
\begin{tabular}{ccccc}
\toprule
$r$ & $b$ & Generic ordinary & Generic cactus & Fixed fibre\\
\midrule
$2$ & $2$ & $1/3$ & $1/3$ & $1/2$\\
$3$ & $4$ & $1/4$ & $1/4$ & $1/4$\\
$4$ & $8$ & $1/5$ & $1/8$ & $1/8$\\
$5$ & $16$ & $1/6$ & $1/16$ & $1/16$\\
$6$ & $32$ & $1/7$ & $1/32$ & $1/32$\\
\bottomrule
\end{tabular}
\end{center}

The surface row explains why a fixed-support estimate alone cannot
give the generic rank in all dimensions. For threefolds both ways
of spanning have the same leading cost. Starting in dimension four
a general vector requires substantially more reduced points than
scheme length. This yields a constraint on nearly optimal schemes,
proved in Section~\ref{sec:efficient}.

\section[Context]{Comparison with previous methods}
\label{sec:context}

\subsection{Schemes and ranks}

Apolarity translates questions about powers of linear forms into
questions about schemes. For the classical theory see Macaulay
\cite{Mac}, Iarrobino and Kanev \cite{IK}, and the treatment of
linear spans in Buczy\'nska and Buczy\'nski \cite{BB}. The
lower bound of Ranestad and Schreyer \cite{RS} uses degrees of
generators of an annihilator and applies to individual forms.
Here our lower bound for a general vector comes from a dimension
count across all possible finite algebras. The asymptotic variable
is the degree of the embedding, with the underlying variety held
fixed. Tensor powers of one fixed vector, as in \cite{CGO}, pose
a different asymptotic problem.

The dehomogenization method of Bernardi and Ranestad \cite{BR} gives a
particularly useful kind of witness. At a chosen point one forms
a local algebra from a functional on polynomials of bounded degree.
The rank of its multiplication pairing is the length used. Ballico,
Bernardi and Gesmundo \cite{BBG} apply related ideas to multihomogeneous
forms. We use this local operation on all sheets of a finite map.

For background on the distinction between ordinary, smoothable and
cactus constructions, see \cite{BB,BGL,BJ}. For the multigraded version of apolarity
on a toric variety see \cite{Gal}. Border cactus rank admits
its own apolarity theory, as developed for toric varieties in
\cite{BBborder}. In this paper the border operation means taking the
closure of the actual union of spans. That convention allows us to use
dimension theory without identifying points in the boundary with any
particular limiting scheme. The construction for the maximum in
Theorem~\ref{th:rank} works before this closure is taken.

The order of the quantifiers differs across problems about high
embeddings. One can fix the scheme length and increase the degree until
the scheme imposes independent conditions, as in work on equations of
secant varieties \cite{BGL,BB}. Here the length at which the cactus
variety fills its ambient space grows on the scale $D^r$. Very ample
systems on $X$ need not separate every scheme of such a length. We
only use interpolation on schemes selected during the proof. The
vector spaces of large jets we interpolate are independent of the
eventual choice of the functional.

\subsection{Gorenstein parameters}

An Artinian local algebra is Gorenstein exactly when its dual can be
generated as a module by one functional. The resulting description
by inverse systems underlies the theory of compressed algebras
\cite{Iarr,IK}. The detailed structure of the associated graded
algebra in the nonhomogeneous case is studied in
\cite{IMM,BJMR}. Our use of a single extra high monomial in
Section~\ref{sec:tail} requires control of the rank of the entire
pairing. Its highest homogeneous part alone would give an incorrect
dimension count.

Gorenstein loci and their smoothability have been studied by
Casnati, Jelisiejew and Notari \cite{CJN}. Questions of component
structure, including elementary components, also arise in
\cite{Jel,IMM2}. Families of finite local schemes enter the
construction of regular maps in \cite{BJJM}. The parameter space of a
scheme with a chosen perfect pairing is closely related to the
self-dual moduli problem in \cite{Iarscheme}. We use a constant-rank
stratification so that the dimension loss from forgetting the
functional is explicit. We allow singular parameter spaces and count
their ordinary dimensions. The distinction from tangent dimension is
significant in view of the nonreduced examples studied in
\cite{Oszer}.

\subsection{The quadric and generalized jets}

For a finite local test algebra $A$, the coefficients of a solution in
$A$ to a polynomial equation are coordinates on a generalized jet
scheme. Musta\c{t}\u{a} \cite[Question 5.10]{Must} asks about the
dimension and irreducibility of iterated jets of homogeneous isolated
hypersurface singularities in a range depending on the degree and the
number of iterations. The split quadratic case suggests using
$2^r$ scalar variables, or $2^{r-1}$ pairs. The number of pairs will
turn out to count the parity classes in $r-1$ directions. One further
direction remains available for an elementary one-variable order
calculation.

The important feature for our purpose is a converse use of the
dimension calculation. Controlling the locus of maps to a quadric
bounds the parameter spaces of \emph{all} Gorenstein quotients of the
test algebra. This approach is compatible with the general
jet-scheme perspective in \cite{Must,ISW}. We give the whole argument
for the quadric, using no singularity criterion for jet schemes and
no characteristic-zero reduction. The split equation remains valid
in characteristic two.

\subsection{Interpolation}

Double points control secant dimensions through the tangent-space
method. The asymptotic vanishing theorem of Alexander and Hirschowitz
\cite[Theorem 1.1]{AH} gives maximal rank for general unions with
bounded multiplicity in high degree under hypotheses satisfied by
$X$. The projective-space double point theorem is discussed by
Brambilla and Ottaviani \cite{BO}. Other approaches include
collisions of fat points \cite{GO} and tropical optimization
\cite{Dr}.

For our prescribed-support problem one multiplicity on the base of a
projection can grow proportionally to $D$. It is useful to have a
single interpolation proof for the whole range of this multiplicity.
We use the following observation in the spirit of Draisma's method.
In the lattice of exponents the translates of
$\{0,\mathbf e_1,\ldots,\mathbf e_r\}$ by an index-$r+1$ sublattice
partition all lattice points. Moreover, an affine separation of
the translates can be chosen with strict inequalities. A determinant
then has a lowest coefficient equal to a product of unimodular
determinants. This gives independence over every characteristic,
including characteristics dividing $r+1$.

\subsection{How the estimates fit together}

For clarity, the logical dependencies are recorded in
Figure~\ref{fig:chain}. The upper and lower estimates on the dimension
of the cactus locus use different parts of the local theory.
In particular, interpolation between compressed lengths strengthens
the punctual theorem but is unnecessary for the generic rank
asymptotic. The reverse direction of the sheaf comparison is what
gives the statement for every target.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small,align=center},
 box/.style={draw=deep!75,fill=deep!4,rounded corners=2pt,text width=36mm,minimum height=13mm,inner sep=2pt},
 fin/.style={box,draw=jade,fill=jade!6},arr/.style={->,thick,draw=deep}]
\node[box] (a) at (0,0) {Quadric\\incidence};
\node[box] (b) at (4.45,0) {Local pairing\\rank bound};
\node[box] (c) at (8.9,0) {Finite projection\\and interpolation};
\node[box] (d) at (0,-2.35) {Punctual\\upper bound};
\node[box] (e) at (4.45,-2.35) {Spans of\\Taylor spaces};
\node[box] (f) at (8.9,-2.35) {Independent\\mixed jets};
\node[fin] (g) at (0,-4.7) {Dimension\\upper bound};
\node[fin] (h) at (4.45,-4.7) {Every target on\\one fixed fibre};
\node[fin] (i) at (8.9,-4.7) {Dimension\\lower bound};
\foreach \s/\t in {a/d,b/e,c/f,d/g,e/h,f/i,c/e,e/i}
 \draw[arr] (\s)--(\t);
\end{tikzpicture}
\caption{The two dimension bounds and the separate argument for
actual representations. The arrow from finite projection to Taylor
spans uses an injection on global sections.}
\label{fig:chain}
\end{figure}

\section[Finite algebras]{Finite algebras and functionals}
\label{sec:algebra}

\subsection{Conventions}

All finite algebras are commutative, unital and finite-dimensional
over $k$. A finite local algebra $A$ has residue field $k$. Write
$\mm_A$ for its maximal ideal, $\length(A)=\dim_k A$ for its length
and $\soc(A)=(0:\mm_A)$ for its socle. Any nonzero ideal $J$
meets $\soc(A)$ nontrivially. Indeed, for the largest $j$ with
$\mm_A^jJ\ne0$, this last space is in the socle. The maximal ideal
is nilpotent, and $\mm_A^{\length(A)}=0$ by strict decrease of its
successive nonzero powers. Strict decrease follows from Nakayama's
lemma. These are standard properties of Artinian rings
\cite{AM,Eis}.

We use the finite local criterion $\dim_k\soc(A)=1$ for $A$ to be
Gorenstein and apply it separately to all factors of a finite algebra.
For $\lambda\in A\dual$ put
\begin{equation}\label{eq:pair}
  B_\lambda(u,v)=\lambda(uv),\qquad
  I_\lambda=\{u\in A:\lambda(uA)=0\}.
\end{equation}
The ideal $I_\lambda$ is the radical of this bilinear form. In
particular, it need not be a radical ideal in the ring-theoretic
sense. It is the largest ideal in $\ker\lambda$, since for any ideal
$J\subset\ker\lambda$ we have $\lambda(JA)=0$.

\begin{lemma}[Perfect quotients]\label{lem:perfect}
For a nonzero $\lambda$, the quotient $A/I_\lambda$ is Gorenstein
and has length $\rank B_\lambda$. For a fixed ideal $I$ with a
Gorenstein quotient of length $h$, the set
\[
                 \{\lambda\in A\dual:I_\lambda=I\}
\]
is nonempty open in $(A/I)\dual$, of dimension $h$.
\end{lemma}
\begin{proof}
The form descends to a perfect pairing on the quotient, of dimension
its rank. For a finite local algebra $B$ carrying a perfect pairing
from a functional $\mu$, the map $b\mapsto b\mu$ identifies $B$
with $B\dual$ as a $B$-module. The elements of the latter killed by
$\mm_B$ form the dual of $B/\mm_B$, of dimension one. Conversely, on
a Gorenstein local algebra a functional nonzero on the socle has
no nonzero ideal in its kernel, by the socle intersection property.
This gives a perfect pairing. In a product, the form is the direct
sum of the forms on the factors. Nonvanishing on the socle of each
factor is an open condition and is achievable simultaneously.
\end{proof}

Multiplying $\lambda$ by a unit leaves $I_\lambda$ unchanged. This
explains why a local trivialization of a line bundle will not affect
the scheme constructed from a chosen functional on its sections.

\subsection{The parameter spaces}

Let $A$ now be local of length $n$. For $1\le h\le n$ let
$\GG_A(h)$ be the locus of ideals $I\subset A$ of codimension $h$
with $A/I$ Gorenstein. One obtains a closed ideal locus in the
Grassmannian of $(n-h)$-planes in $A$ by imposing invariance under the
multiplication operators of a basis of $A$. The Gorenstein condition
is open there. In a local trivialization of the universal quotient
it amounts to the determinant of the multiplication pairing, as a
polynomial in the dual coordinates, having some nonzero coefficient.
This test works because $k$ is infinite. Write
\[
                    g_A(h)=\dim\GG_A(h),
               \qquad \dim\varnothing=-\infty .
\]

The Hilbert scheme and its universal family are used in the standard
sense of \cite{Gro,FG}. Here one can also construct the needed
punctual loci directly on Grassmannians. Write
\[
           T_{r,m}=k[u_1,\ldots,u_r]/(u_1,\ldots,u_r)^m.
\]
All length-$h$ quotients supported at the origin factor through
$T_{r,h}$. The functor of subschemes of that fixed thickening gives
a closed subscheme of the Hilbert scheme. It has precisely the desired
closed points before restricting to the Gorenstein locus. Consequently
\begin{equation}\label{eq:gTh}
                     g_r(h)=g_{T_{r,m}}(h)
                       \quad\text{for }m\ge h .
\end{equation}
Equality here concerns dimensions. It requires no assertion that a
family over a nonreduced base factors through the same thickening
whenever all its closed fibres do.

\begin{lemma}[Forgetting the functional]\label{lem:forget}
The set
\[
       \Lambda_h(A)=\{\lambda\in A\dual:\rank B_\lambda=h\}
\]
has dimension $g_A(h)+h$ for $1\le h\le n$.
\end{lemma}
\begin{proof}
On a constant-rank stratum the kernel of the universal matrix varies
regularly in the Grassmannian. Explicitly, where a given rank-$h$
minor is invertible, solving for the corresponding coordinates
expresses that kernel as the graph of a matrix of regular functions.
The map $\lambda\mapsto I_\lambda$ lands in $\GG_A(h)$. It is
surjective by Lemma~\ref{lem:perfect} and its fibres have dimension
$h$. Equivalently the source is the open set of perfect functionals
on the universal quotient bundle, with inverse given by pullback to
$A$. This proves the dimension formula even in the presence of
several components.
\end{proof}

The choice of affine functionals matters here. Projectivizing would
give fibre dimension $h-1$. In the incidence argument that follows we
remove the zero functional but keep its scalar multiples as distinct
parameters.

\section[Quadric incidence]{An exact dimension identity for a split quadric}
\label{sec:incidence}

Let $m\ge1$ and
\[
           Q_m=\left\{\sum_{i=1}^m X_iY_i=0\right\}
                    \subset\A^{2m}.
\]
For a finite local algebra $A$ of length $n$, denote by $Q_m(A)$
the affine $k$-scheme defined by the $n$ coefficient equations of
the displayed quadratic relation in $A$. A choice of basis of $A$
identifies the ambient affine space with $\A^{2mn}$. This is the
scheme of maps from $\spec A$ to $Q_m$. Write
\[
       Z_m(A)=\{(x,y)\in Q_m(A):x_i\in\mm_A\ (1\le i\le m)\}.
\]
The distinction between $Z_m(A)$ and the locus with both $x$ and
$y$ in the maximal ideal is important. The former is easier to
measure exactly, and its complement has a simple description.
Set
\begin{equation}\label{eq:E}
        E_m(A)=\dim Z_m(A)-(2m-1)n .
\end{equation}

\begin{proposition}[Incidence identity]\label{prop:incidence}
For every finite local $A$ and integer $m\ge1$,
\begin{equation}\label{eq:incidence}
          E_m(A)=\max_{1\le h\le n}\{g_A(h)-(m-1)h\}.
\end{equation}
In particular $E_m(A)\ge1-m$ and equality holds precisely when
$g_A(h)\le(m-1)(h-1)$ for all $h$.
\end{proposition}

\begin{proof}
For $x\in\mm_A^m$, with this power denoting a Cartesian product,
let
\[
       J_x=x_1 A+\cdots+x_m A,\qquad c(x)=\dim_k A/J_x .
\]
We have $c(x)\ge1$. Consider the auxiliary incidence
\[
   T=\{(x,\lambda)\in (\mm_A)^{\times m}\times (A\dual\setminus\{0\})
                             :\lambda(J_x)=0\}.
\]
First project to $x$. The fibre of $T$ over $x$ is the punctured
dual of $A/J_x$, of dimension $c(x)$. The fibre of $Z_m(A)$ over
the same point is the kernel of
\[
  A^{\times m}\longrightarrow A,\qquad y\longmapsto\sum x_i y_i .
\]
Its dimension is $mn-(n-c(x))=(m-1)n+c(x)$. Partitioning
$(\mm_A)^{\times m}$ according to the rank of this linear map
gives finitely many locally closed strata with constant fibre
dimensions for both projections. Hence
\begin{equation}\label{eq:Tx}
                 \dim Z_m(A)=(m-1)n+\dim T.
\end{equation}
The subtraction of the zero functional is harmless here since
$c(x)>0$. Allowing a unit among the $x_i$ would destroy that
property.

Next project $T$ to $\lambda$. The condition $\lambda(J_x)=0$
is equivalent to $x_i\in I_\lambda$ for each $i$. A proper ideal
of $A$ lies in $\mm_A$, so the maximal ideal condition is automatic.
Over $\Lambda_h(A)$ the fibres have dimension $m(n-h)$.
Lemma~\ref{lem:forget} yields
\[
             \dim T=\max_{1\le h\le n}
                      \{g_A(h)+h+m(n-h)\}.
\]
Combining with \eqref{eq:Tx} and subtracting $(2m-1)n$ gives
\eqref{eq:incidence}. The quotient onto the residue field is the
unique length-one quotient, giving the term $1-m$.
\end{proof}

\subsection{Recovering geometric properties}

For $m\ge2$, the quadric $Q_m$ itself is integral and smooth away
from zero. A useful feature of the dimension identity is that it
also tests integrality of the schemes obtained by taking values
in $A$.

\begin{corollary}\label{cor:irreducible}
Let $m\ge2$. The following criteria hold.
\begin{enumerate}
\item $Q_m(A)$ is pure of expected dimension $(2m-1)n$ if and only
if $g_A(h)\le(m-1)h$ for every $h$.
\item $Q_m(A)$ is integral of expected dimension if and only if
$g_A(h)<(m-1)h$ for every $h$.
\item If $E_m(A)\le-2$, then $Q_m(A)$ is normal.
\end{enumerate}
In either of the first two positive cases the scheme is a complete
intersection.
\end{corollary}

\begin{proof}
The open subset with some $x_i$ a unit projects to a nonempty open
of $A^{\times m}$. On each unit chart we solve for $y_i$ using
multiplication by $x_i^{-1}$. Thus the open is the total space of a
vector bundle of rank $(m-1)n$ over an irreducible smooth base.
Inversion is regular on the units, for instance by inverting the
matrix of multiplication by $x_i$. The open has dimension
$(2m-1)n$, and its complement is $Z_m(A)$.

Every component has at least that dimension by the bound on the
height of an ideal generated by $n$ equations in affine space
\cite{Eis}. A nonpositive excess therefore characterizes pure expected
dimension. In this case the $n$ equations give a complete intersection,
using the regular sequence criterion in a polynomial ring. Strict
negativity precludes any component in the complement of the open,
so the scheme is irreducible. Being generically smooth and
Cohen--Macaulay, it is reduced. Conversely the complement of a
nonempty open in an irreducible variety has strictly smaller dimension.
Finally $E_m(A)\le-2$ puts the entire possible nonsmooth locus in
codimension at least two. Serre's normality criterion applies
\cite{Mat}.
\end{proof}

\begin{example}[Two elementary tests]\label{ex:two}
For $A=k[z]/z^n$ there is a unique quotient of each length
$1\le h\le n$, all Gorenstein. Formula~\eqref{eq:incidence} gives
$E_m(A)=1-m$. In the other extreme, take $A=k\oplus U$ with
$U^2=0$ and $\dim U=r\ge1$. The only Gorenstein quotients have
length one or two. The length-two ideals are the hyperplanes of $U$.
Thus
\[
                  E_m(A)=\max\{1-m,\ r-1-2(m-1)\}.
\]
In particular $Q_2(A)$ has excess zero on the complement when
$r=3$. The weak and strict inequalities in
Corollary~\ref{cor:irreducible} cannot be interchanged.
\end{example}

\subsection{Embedding dimension and truncation}

If $\edim A=\dim\mm_A/\mm_A^2\le r$, there is a surjection
$T_{r,n}\to A$. Indeed one chooses lifts of a spanning set in
$\mm_A/\mm_A^2$ and uses successive powers of $\mm_A$ to express
every element as a polynomial in the lifts. The powers terminate by
nilpotence. For a fixed surjection the locus of ideals of the source
containing its kernel is closed. Pulling back ideals therefore gives
\begin{equation}\label{eq:compare}
                  g_A(h)\le g_r(h),\qquad 1\le h\le n.
\end{equation}
This reduction is one-sided. To attain the bound for a specified
length $h$ one may take the much larger algebra $T_{r,h}$,
by \eqref{eq:gTh}. Thus proving the uniform upper estimate using
a total-degree truncation entails no loss in the punctual problem.

\section[Parity degeneration]{A degeneration into disjoint products}
\label{sec:parity}

We prove the upper bound of Theorem~\ref{th:punctual}. Fix an
integer $M\ge1$, put $A=T_{r,M}$, and denote its length by $n$.
Distinguish the last variable, called $z$. Write the remaining variables
as $u=(u_1,\ldots,u_{r-1})$. Multi-indices are nonnegative integral
vectors, $|\beta|=\sum_i\beta_i$ and $\|\beta\|^2=\sum_i\beta_i^2$.
The number $m$ in the incidence identity is now $b=2^{r-1}$.
Index the $b$ pairs by $s\in\{0,1\}^{r-1}$.

\subsection{Choice of weights}

Use the unique expansions
\begin{align*}
 x_s&=\sum_{|\beta|<M}u^\beta x_{s,\beta}(z),\\
 y_s&=\sum_{|\gamma|<M}u^\gamma y_{s,\gamma}(z),
\end{align*}
where the coefficient polynomials have degrees less than $M-|\beta|$
and $M-|\gamma|$ respectively. We regard all scalar coefficients
as variables and retain the linear equations
\begin{equation}\label{eq:linx}
                         x_{s,0}(0)=0
                         \qquad(s\in\{0,1\}^{r-1}).
\end{equation}
In particular we first take initial forms of the quadratic equations
in the full polynomial ring with all coefficients present.

Assign to each coefficient of $x_{s,\beta}$ the integer weight
$\|2\beta-s\|^2$ and to each coefficient of $y_{s,\gamma}$
the weight $\|2\gamma+s\|^2$. The total weight of a term contributing
to $u^\alpha$ is, when $\beta+\gamma=\alpha$,
\begin{equation}\label{eq:weights}
  \|2\beta-s\|^2+\|2\gamma+s\|^2
       =2\|\alpha\|^2+2\|\beta-\gamma-s\|^2 .
\end{equation}
This equality of integers is used to compare powers of a parameter.
Its meaning is independent of the image of the integer $2$ in $k$.

\begin{lemma}[Selected coefficients]\label{lem:weights}
For $|\alpha|<M$ write $\alpha=2q+s$ uniquely, with $s$ a binary
vector. Put $l=M-|\alpha|$. The least-weight parts of the coefficient
equations for $u^\alpha$ are precisely the $l$ equations
\begin{equation}\label{eq:block}
         x_{s,q+s}(z)y_{s,q}(z)\equiv0\pmod {z^l}.
\end{equation}
No scalar variable in these products occurs in a product selected
for another $\alpha$.
\end{lemma}
\begin{proof}
Equality at the minimum $2\|\alpha\|^2$ in \eqref{eq:weights}
requires $\beta-\gamma=s$. This forces $\gamma=q$ and
$\beta=q+s$, and fixes the parity vector as claimed. Both coefficient
polynomials have at least $l$ coefficients. Each required coefficient
of $z^j$, $0\le j<l$, is therefore a nonzero polynomial in the full
set of variables. Each of its summands uses different $x$ and $y$
indices, so cancellation in positive characteristic is impossible.
Finally either index $(s,q+s)$ or $(s,q)$ in the respective family
recovers $q$ and hence $\alpha$. This proves disjointness.
\end{proof}

\subsection{Why the dimension increases in the special system}

For a polynomial $f$ among the chosen equations let $\nu(f)$ be the
least weight of its monomials. Replace $f$ by
\[
                  \tau^{-\nu(f)} f((\tau^{w_j}v_j)_j),
\]
where $v_j$ runs over all scalar variables with weights $w_j$.
These are polynomials. For $\tau\ne0$ they give a scheme isomorphic
to the original one. At zero they give the least-weight forms,
including the unchanged linear equations \eqref{eq:linx}. It would
be too strong to assume these forms generate the full initial ideal.
The following inequality is sufficient.

\begin{lemma}\label{lem:semi}
The dimension of $Z_b(A)$ is no larger than the dimension of the
system \eqref{eq:block} together with \eqref{eq:linx}.
\end{lemma}
\begin{proof}
All the equations in this family are homogeneous in ordinary total
degree in the scalar variables. Projectivize those variables to
obtain a closed subscheme of $\PP^{2bn-1}\times\A^1$ proper over
$\A^1$. Fibre dimension is upper semicontinuous for this proper map
\cite{Har,Stacks}. All fibres outside zero are isomorphic. The
dimension at zero is therefore at least the common dimension away
from zero. The cones have nonzero points, since $x=0$ and arbitrary
$y$ always solve the equations. Passing back to cones adds one to
both dimensions.
\end{proof}

\subsection{A one-variable calculation}

The zero-product locus in two copies of $k[z]/z^l$ is a union of
linear subspaces. Give zero the order $l$ and any other polynomial
its usual least exponent. For a product to vanish the two orders
must sum to at least $l$. Hence the locus is
\[
     \bigcup_{j=0}^l
          \big(z^j k[z]/z^l\big)\times
          \big(z^{l-j} k[z]/z^l\big),
\]
where each factor denotes the image of the indicated ideal in the
truncated ring. Every subspace in this union has dimension $l$.
Consequently the cost in codimension is exactly $l$. Extra
coefficients beyond the first $l$ in either input are free.

By Lemma~\ref{lem:weights} the product conditions together cost
\[
                  \sum_{|\alpha|<M}(M-|\alpha|)=n
\]
dimensions, by counting the monomials $u^\alpha z^j$ of $A$.
For each $s\ne0$, no $x_{s,0}(0)$ occurs in a selected product,
because its first input has multi-index $q+s$. Thus $b-1$ of the
linear equations are independent on free coordinates of the
product system. We need no contribution from $x_{0,0}(0)=0$.
This last condition can already hold on a component of the
zero-product locus.

\begin{proposition}\label{prop:parity}
For every $M\ge1$,
\[
             E_b(T_{r,M})=1-b .
\]
In particular $g_r(h)\le(b-1)(h-1)$ at every length.
\end{proposition}
\begin{proof}
The dimension of the special system is at most $2bn-n-(b-1)$.
Lemma~\ref{lem:semi} gives the same upper bound for $\dim Z_b(A)$.
The lower bound on $E_b$ in Proposition~\ref{prop:incidence}
proves equality. Taking $M=h$ and using \eqref{eq:gTh} gives
the punctual upper bound.
\end{proof}

\begin{example}[The two-dimensional truncation]\label{ex:parity}
If $r=2$, write $s=0,1$. The outputs with even exponent $2q$ use
$x_{0,q}y_{0,q}$, and those with odd exponent $2q+1$ use
$x_{1,q+1}y_{1,q}$. The coefficient $x_{1,0}(0)$ is unused.
We obtain $g_2(h)\le h-1$. Conversely the ideals
\[
       \left(z^h,\ u_1-\sum_{i=1}^{h-1}c_i z^i\right)
\]
give $h-1$ parameters of distinct Gorenstein quotients, as the
image of $u_1$ in $k[z]/z^h$ determines all the $c_i$. Hence
$g_2(h)=h-1$. The classical punctual surface theory gives much
more information about irreducibility in characteristic zero
\cite{Briancon}.
\end{example}

\section[Every length]{Inverse systems through every length}
\label{sec:tail}

\subsection{Counting degrees}

Set $S=k[u_1,\ldots,u_r]$. For $i\ge0$ let $P_i$ be the space of
homogeneous polynomials of degree $i$, and put
\[
      p_i=\binom{i+r-1}{r-1},\qquad
      H_i=\sum_{j<i}p_j=\binom{i+r-1}{r}.
\]
In particular $H_0=0$. We will use the sequences
\begin{equation}\label{eq:cl}
           c_t=H_t+H_{t+1},\qquad S_t=H_{2t+1}
                              \qquad (t\ge0).
\end{equation}
The letter $S_t$ here denotes a number. The degree-$t$ polynomial
space is always denoted by $P_t$. The local span construction will
obtain $S_t$ independent directions using at most $c_t$ units of
length.

For a functional on a truncation, one may record its values on the
individual monomials as coefficients in the dual monomial basis.
This is the divided-power convention for inverse systems. In particular
adding a dual monomial of degree $d$ changes only the value on its
matching monomial. There are no factorials in either this operation
or the entries of the pairing \eqref{eq:pair}.

\begin{lemma}[A uniform rank bound]\label{lem:localrank}
For every functional on $T_{r,2t+1}$ the multiplication pairing has
rank at most $c_t$. For a functional on $T_{r,2t+2}$ the analogous
bound is $2H_{t+1}$.
\end{lemma}
\begin{proof}
For the first assertion the rows indexed by monomials of degree
strictly greater than $t$ are supported in the columns of degree
less than $t$. Their joint rank is at most $H_t$. All remaining
rows number $H_{t+1}$. For the second assertion the high rows
of degree strictly greater than $t$ are supported in degrees at
most $t$. There are at most $H_{t+1}$ dimensions on each side
of this count.
\end{proof}

The numbers $c_t$ are the lengths of the compressed examples of even
socle degree in embedding dimension $r$. To obtain the lower bound
at all lengths we need enough freedom to fill the gaps
\[
                      c_{t+1}-c_t=p_t+p_{t+1}.
\]
A large power on one coordinate can fill an arbitrary such gap.
The main issue is that modifying the functional can change the rank
of the lower-degree portion of the form. We give a block elimination
which avoids this problem.

\subsection{Simultaneous maximal rank in top degree}

\begin{lemma}[Evaluation criterion]\label{lem:eval}
If $U\subset P_i$ and $W\subset P_{2t-i}$ are subspaces with
$\dim U\le\dim W$, a general $\lambda\in P_{2t}\dual$ makes
\[
             U\times W\longrightarrow k,\qquad
                           (f,g)\longmapsto\lambda(fg)
\]
of rank $\dim U$. Finitely many such requirements may be imposed
simultaneously.
\end{lemma}
\begin{proof}
Write $d=\dim U$. The evaluations at points of $\A^r$ span the dual
of any finite-dimensional space of polynomials, since $k$ is
infinite. Thus evaluation at $d$ general points gives an isomorphism
on $U$ and a surjection on $W$ to $k^d$. The two conditions are
nonempty open subsets of the same irreducible space of ordered
point tuples, so both can be met. Taking $\lambda$ to be the sum of
evaluations at these points realizes the pairing as the pullback of
the ordinary dot product on $k^d$. This is a nondegenerate bilinear
form in any characteristic. Maximal rank is open in $P_{2t}\dual$.
Intersect the finitely many resulting dense open sets.
\end{proof}

For $d>0$, put $P'_d=\Span\{u^\alpha:|\alpha|=d,\ u^\alpha\ne u_1^d\}$.
For $0\le i<t$ we have
\[
                  \dim P'_{2t-i}=p_{2t-i}-1\ge p_i .
\]
Indeed $p_d$ is strictly increasing when $r\ge2$.
Choose a top-degree functional $\lambda_{2t}$ with the following
properties.
\begin{enumerate}
\item For each $0\le i<t$ the pairing of $P_i$ with $P'_{2t-i}$
has rank $p_i$.
\item The pairing on $P_t$ is nonsingular.
\item For $t\ge1$, the pairing restricted to $P'_t$ is nonsingular.
\end{enumerate}
Lemma~\ref{lem:eval} applies to the third condition with both factors
equal to $P'_t$. A nonsingular form on the larger $P_t$ alone would
not suffice.

\subsection{A single extra monomial}

\begin{proposition}[Rank interpolation]\label{prop:tail}
Let $t\ge1$ and $j\ge0$. In $T_{r,2t+j+1}\dual$ consider all
functionals $\lambda$ with freely chosen values through degree
$2t$. For $j>0$ impose
\[
                   \lambda(u_1^{2t+j})=1
\]
and set every other value above degree $2t$ to zero. On a dense
open of this affine family of dimension $S_t$ the rank of
$B_\lambda$ is $c_t+j$.
\end{proposition}
\begin{proof}
Take $\lambda_{2t}$ as above and arbitrary parameters below degree
$2t$. Decompose the monomial basis into low, middle and high degrees,
meaning degrees less than $t$, equal to $t$, and greater than $t$.
Write $U$ for the low space. Its dimension is $H_t$.
Every high monomial involving a variable other than $u_1$ pairs
trivially with every middle and every high monomial. Indeed the total
degree exceeds $2t$, and the product cannot be the distinguished
pure power.

For each $0\le i<t$ select a $p_i$-dimensional space in $P'_{2t-i}$
paired perfectly with $P_i$ by $\lambda_{2t}$. Let $W$ be the sum
of the selected spaces. The pairing of $U$ with $W$ is perfect,
since in increasing order of $i$ on both sides the matrix is block
triangular with invertible diagonal. Entries pairing degree $i'$ with
one of the selected directions of degree $2t-i$ vanish if $i'>i$.
There is no need to constrain any lower-degree parameter.

Choose a complement $R$ to $U\oplus W$ consisting of the whole middle
space, the pure high powers, and the remaining nonpure high
directions. The matrix in this splitting has the form
\[
             \begin{pmatrix}
              A&B&C\\
              B^{\mathsf T}&0&0\\
              C^{\mathsf T}&0&E
             \end{pmatrix},
             \qquad B\ \text{invertible}.
\]
Replacing the basis vectors of $R$ by their differences with
appropriate vectors of $W$ kills $C$. The block $E$ remains unchanged
because $W$ pairs trivially with $W$ and $R$. The first two blocks
therefore contribute exactly $2H_t$ to the rank. This argument uses
no division by two.

For $j=0$, $E$ is zero outside the middle block, which has rank $p_t$.
This gives $2H_t+p_t=c_t$. Suppose now that $j>0$. For the pure high
powers of degrees
\[
                    t+1,\ t+2,\ \ldots,\ t+j-1
\]
the pairing is the reverse identity matrix, since two such exponents
sum to $2t+j$ exactly on its reverse diagonal. These vectors pair
trivially with the rest of $R$. They contribute $j-1$ dimensions,
with an empty block when $j=1$.

The power $u_1^{t+j}$ pairs with $u_1^t$ with value one, and
vanishes on every other monomial in the remaining block. All
higher powers are orthogonal to all of $R$. On the space
$P'_t\oplus k u_1^t\oplus k u_1^{t+j}$ we obtain the matrix
\[
              \begin{pmatrix}
                   M&v&0\\
                   v^{\mathsf T}&a&1\\
                   0&1&0
              \end{pmatrix},
\]
where $M$ is the restriction to $P'_t$. Its determinant is
$-\det M\ne0$, so the contribution is $p_t+1$. The remaining
nonpure high directions contribute nothing. The total rank is
$2H_t+(j-1)+(p_t+1)=c_t+j$.
\end{proof}

\begin{example}[Between two compressed lengths]\label{ex:compressed}
Let $r=3$ and $t=2$. Then $H_2=4$, $H_3=10$, $c_2=14$,
$c_3=30$ and $S_2=35$. For length $19$ take $j=5$ and add the
dual monomial of $u_1^9$. The low and selected high spaces contribute
eight dimensions. The powers of degrees $3,4,5,6$ contribute four
more. The six quadrics together with $u_1^7$ give the remaining
seven. The pairing on the five-dimensional space of quadrics missing
$u_1^2$ is precisely the restricted matrix needed in the last step.
The example illustrates why counting the new high monomials without
checking the middle block would be unreliable.
\end{example}

\subsection{The lower bound for punctual schemes}

\begin{proof}[Proof of the punctual bounds in Theorem~\ref{th:punctual}]
The upper estimate is Proposition~\ref{prop:parity}. For the lower
bound let $t$ be maximal with $c_t\le h$ and put $j=h-c_t$.
For $h\ge c_1$ we have $t\ge1$. The parameter space in
Proposition~\ref{prop:tail} has dimension $S_t$, and a dense open
maps to the punctual Gorenstein locus of length $h$. Its fibres have
dimension at most $h$ by Lemma~\ref{lem:perfect}, applied to the
particular truncated algebra used there. Every quotient in that
image defines a punctual scheme in $\A^r$. Hence
\begin{equation}\label{eq:punlower}
                         g_r(h)\ge S_t-h .
\end{equation}
This use of the fibre bound does not assume that all perfect
functionals of a given quotient belong to our affine family.

For fixed $r$ the binomial expressions give
\begin{align*}
        c_t&=\frac{2t^r}{r!}+O_r((t+1)^{r-1}),\\
        S_t&=\frac{2^rt^r}{r!}+O_r((t+1)^{r-1}),\\
          0\le j&<p_t+p_{t+1}=O_r((t+1)^{r-1}).
\end{align*}
In particular $S_t=bh+O_r(h^{1-1/r})$. Substitution into
\eqref{eq:punlower} proves the estimate. Enlarge the constant to
cover the finitely many omitted lengths. A curvilinear quotient
exists at every length.
\end{proof}

For later use we record two consequences of the proof. The first is
that compression supplies a length bound even for exceptional
functionals, by Lemma~\ref{lem:localrank}. The second is the uniform
estimate
\begin{equation}\label{eq:round}
  |S_t-bc_t|+c_{t+1}-c_t+S_{t+1}-S_t
                      \le C_r(t+1)^{r-1}
                       \quad(t\ge0).
\end{equation}
It follows directly by expansion of the binomial polynomials.
In the global argument $t$ will be bounded by $D+O(1)$, so the
right side is of the order of a single degree layer of monomials.

\section[Jet consequences]{The exact split-quadric threshold}
\label{sec:threshold}

We can now give a two-sided consequence of the punctual theorem.
An $r$-fold rectangular truncation means
\[
          A_{\mathbf d}=k[z_1,\ldots,z_r]/
                   (z_1^{d_1},\ldots,z_r^{d_r}),\qquad d_i\ge1.
\]
Its points on an affine scheme describe successive ordinary jets of
orders $d_i-1$, since polynomial evaluation in the successive
truncated polynomial algebras gives the same coefficient equations.

\begin{theorem}\label{th:split}
Let $r\ge2$, $b=2^{r-1}$ and $m\ge2$.
\begin{enumerate}
\item If $m\ge b$, for every finite local $A$ with $\edim A\le r$
the scheme $Q_m(A)$ is an integral complete intersection of the
expected dimension, with $E_m(A)=1-m$. It is normal if $m\ge3$.
\item If $m<b$, for each sufficiently large $d$ the rectangular
test $d_1=\cdots=d_r=d$ gives a scheme with a component of
dimension greater than expected and also a component of expected
dimension.
\end{enumerate}
\end{theorem}
\begin{proof}
In the first assertion \eqref{eq:compare} and
Proposition~\ref{prop:parity} give
\[
 g_A(h)-(m-1)h\le (b-m)h-(b-1)\le1-m .
\]
The length-one term gives equality. Corollary~\ref{cor:irreducible}
applies. For the second assertion choose any sufficiently large
$h$ that
\[
                 (b-m)h>K_r h^{1-1/r}.
\]
Every length-$h$ punctual scheme factors through $A_{\mathbf d}$
if $d_i\ge h$ for all $i$. Thus $g_{A_{\mathbf d}}(h)=g_r(h)$
and the right side of \eqref{eq:incidence} is positive.
The open unit chart still has dimension $(2m-1)\ell(A_{\mathbf d})$.
Its closure is a component of expected dimension because the chart
is a nonempty irreducible open in the scheme. The excess gives a
larger component.
\end{proof}

\begin{remark}
At $m=b=2$ the normality conclusion can fail for general local tests.
Take $A=k\oplus k^2$ with square-zero maximal ideal. The scheme
$Q_2(A)$ has dimension nine. The locus with all four coordinates in
$\mm_A$ has dimension eight and lies in the singular locus, since
the differential of the equation has image in $\mm_A$ at every
such point. Hence the complete intersection is singular in
codimension one. This calculation separates the claim of
integrality from that of normality.
\end{remark}

In characteristic zero a nondegenerate quadratic form in an even
number of variables is split over $k$. In odd dimension the required
positive assertion extends by allowing extra variables. We give the
argument because a specialization to a subspace in the opposite
direction would not suffice.

\begin{corollary}\label{cor:quadric}
Over an algebraically closed field of characteristic zero let
$Y\subset\A^n$ be a quadric cone smooth off its vertex with a
nondegenerate defining quadratic form. If $n\ge2^r$, every test by
a finite local algebra of embedding dimension at most $r$ gives an
integral complete intersection of expected dimension.
\end{corollary}
\begin{proof}
Write the equation as $\sum_{i=1}^b x_i y_i+f(w)=0$ with
$n-2b$ additional scalar variables $w$ and $f$ homogeneous quadratic
or zero. In the coefficient scheme over $A$, impose $x_i\in\mm_A$.
Give all $w$-coefficients weight one and the others weight zero.
The same projective semicontinuity argument as in
Lemma~\ref{lem:semi} bounds this locus by the dimension of $Z_b(A)$
plus $(n-2b)\ell(A)$. Its codimension relative to the expected
dimension is at least $b-1>0$. On the complementary open one solves
for the partner of a unit as before. The proof of
Corollary~\ref{cor:irreducible} gives the result.
\end{proof}

This proves the positive assertion in the quadratic case of
\cite[Question 5.10]{Must}. We use the split equation itself in all
characteristics elsewhere in this paper. No statement about
arbitrary isolated hypersurface singularities of degree above two is
needed here.

\section[Moving supports]{From punctual to global Gorenstein loci}
\label{sec:moving}

\subsection{Ordering the support}

Let $\GG_X(h,q)$ be the locus of Gorenstein subschemes of length
$h$ with $q$ distinct geometric support points. We use the dimension
of a constructible subset to mean the dimension of its closure. Give
the support an ordering and let $(h_1,\ldots,h_q)$ be the local
lengths. We first compute the dimension for this fixed list. A
punctual scheme of length $l$ at $x$ lies in the $l$th infinitesimal
neighbourhood in our convention, with local ring
$\OO_{X,x}/\mm_x^l$. Smoothness identifies this ring with $T_{r,l}$.
One can use any regular system of parameters and pass to the
completion, which does not change the quotient. It follows that the
Gorenstein parameter space for that point has dimension $g_r(l)$.

Here is a way to make this calculation in families. On $X\times X$ the
$l$th thickening of the diagonal, given by the $l$th power of its
ideal, is finite flat over the first factor. Locally its algebra is the
principal parts algebra, free with basis the monomials of total
degree less than $l$ in coordinate differences. To see this on an
\'etale coordinate open, use the lifting property of an \'etale
morphism for the successive nilpotent thickenings of the diagonal.
The corresponding assertion on $\A^r$ is the polynomial expansion
in the differences. Equivalently the map of truncated algebras is
an isomorphism on associated graded pieces, since the differentials
of the coordinates form a basis. The relative ideal Grassmannian
description of Section~\ref{sec:algebra} therefore gives a locally
trivial family of punctual Gorenstein loci on such an open.

\begin{proposition}[Fixed partition]\label{prop:partition}
The dimension of the Gorenstein locus on $X$ with the given unordered
multiset of local lengths $h_1,\ldots,h_q$ is
\begin{equation}\label{eq:partition}
                       rq+\sum_{i=1}^q g_r(h_i).
\end{equation}
If the $q$ distinct support points are fixed in advance and the
lengths assigned to them, the dimension is $\sum_i g_r(h_i)$.
\end{proposition}
\begin{proof}
Use the open set of ordered distinct points in $X^q$, of dimension
$rq$. The product over this base of the relative punctual loci
above has the dimension in \eqref{eq:partition}. This follows
on products of coordinate opens, and one can attain the dimension
on a single nonempty such product by taking all points in the
same open. The union of the disjoint finite flat families is
finite flat of degree $\sum h_i$, hence gives a morphism to the
Hilbert scheme. Every scheme of the given type arises in this way,
and the fibres on closed points are finite because the ordering is
the only ambiguity. The dimension theorem for fibres gives the
formula. The same argument over the specified tuple of distinct
points proves the second statement.
\end{proof}

The construction only needs control on geometric points of the
parameter spaces for this dimension argument. It is unnecessary to
choose an ordering of support points regularly on a whole Hilbert
scheme stratum. That would obscure the role of inseparable maps of
parameter spaces in positive characteristic.

\subsection{A two-variable dimension estimate}

\begin{theorem}\label{th:globalG}
Uniformly in $1\le q\le h$ one has
\begin{align}
  0&\le (b-1)(h-q)+rq-\dim\GG_X(h,q)\nonumber\\
   &\le K'_r(h-q+1)^{1-1/r} .\label{eq:globalG}
\end{align}
For $r=2$ the upper bound on dimension is attained at every pair
$(h,q)$. For a fixed list of $q$ distinct points with arbitrary
positive local lengths of sum $h$, the same estimates hold after
omitting the term $rq$.
\end{theorem}
\begin{proof}
For the upper bound use \eqref{eq:partition} and
$g_r(h_i)\le(b-1)(h_i-1)$, then take the finite union over
partitions. For the lower bound assign length $h-q+1$ to the first
point and one to each of the others. Apply the punctual lower bound
only to the first point. This is why there is no factor growing
with $q$ in the error. In dimension two
Example~\ref{ex:parity} gives equality for every partition.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:punctual}]
The upper bound in \eqref{eq:globalG} on dimension equals
\[
                    (b-1)h+(r+1-b)q.
\]
For $r=2,3$ this is at most $rh$, achieved by the reduced locus.
For $r\ge4$ it is largest at $q=1$. The lower estimate at that
same $q$ has the asserted leading term and error.
\end{proof}

\begin{corollary}\label{cor:components}
For $r\ge4$ and all sufficiently large $h$, the Gorenstein locus of
length $h$ on $X$ has points outside the closure of the reduced
locus. Any irreducible component of maximal dimension has general
support size $O_r(h^{1-1/r})$.
\end{corollary}
\begin{proof}
For $r\ge4$ we have $b-1>r$. Thus the dimension of the full
Gorenstein locus exceeds $rh$ for large $h$. The closure of the
reduced locus has dimension $rh$. On any component of maximal
dimension some support count occurs on a dense open subset, by the
finite constructible stratification. Comparing its upper bound with
the lower bound at $q=1$ gives
\[
        (b-r-1)(q-1)\le K'_r h^{1-1/r},
\]
which proves the assertion.
\end{proof}

This argument compares dimensions only. It gives no description of
all components of the punctual locus or all possible local Hilbert
functions. The support estimate allows several fat points whose
lengths grow at different rates.

\section[Bounds on spans]{Functionals on finite schemes and dimension bounds}
\label{sec:upper}

\subsection{Linear spans in families}

For a finite scheme $Z\subset X$ define
\begin{equation}\label{eq:span}
         \Span_D(Z)=\op{im}\big(
         H^0(Z,L^D|_Z)\dual\longrightarrow V_D\dual\big).
\end{equation}
The image is the annihilator of the sections vanishing on $Z$,
by duality of finite-dimensional vector spaces. Thus
$\PP(\Span_D(Z))$ is the linear span in the embedding by $L^D$,
with its scheme-theoretic interpretation by hyperplanes. In
particular this definition does not require surjectivity of the
restriction of $V_D$ to $Z$.

Over $\hilb^l(X)$ the pushforward of $L^D$ from the universal
family is locally free of rank $l$. Indeed the family is finite
flat of degree $l$ and the restriction of $L^D$ is invertible.
Evaluation of sections, followed by duality, realizes the union
of the spaces \eqref{eq:span} as the image of the dual vector
bundle in $V_D\dual$. Restricting to any constructible locus of
schemes thus gives a constructible image by Chevalley's theorem
\cite{Har,Stacks}. If the locus has dimension $d$, that image
has dimension at most $d+l$. The dimension of the fibre of the
restriction map may jump without affecting the bound.

\begin{lemma}[Eliminating redundant local components]\label{lem:reduce}
Suppose $v\ne0$ belongs to $\Span_D(Z)$ where $Z$ has length $h$
and $q$ support points. There is a Gorenstein subscheme
$Z'\subset Z$ of length $l$ with $u$ support points such that
\[
             v\in\Span_D(Z'),\qquad
             1\le u\le q,\qquad l-u\le h-q .
\]
If $Z$ has minimum possible length for $v$ it is Gorenstein.
\end{lemma}
\begin{proof}
Lift $v$ to a functional on $H^0(Z,L^D|_Z)$. Trivialize the line
bundle separately on each local factor. This gives a functional on
the algebra $H^0(Z,\OO_Z)$. Quotient by the ideal in
\eqref{eq:pair} for that functional. The functional factors through
the quotient, so \eqref{eq:span} holds for the resulting subscheme.
Lemma~\ref{lem:perfect} gives the Gorenstein property. Every
discarded point accounts for at least one lost unit of length, so
$h-l\ge q-u$. If no length can be lost the quotient map is an
isomorphism. The case $v=0$ can be treated using the empty scheme.
\end{proof}

\begin{proposition}[Upper bounds with moving or fixed supports]
\label{prop:dimupper}
For every $D,h,q$ as above,
\begin{equation}\label{eq:dimupper}
             \dim\CC_D(h,q)\le\min\{N,b(h-q)+(r+1)q\}.
\end{equation}
When the $q$ points are prescribed, the right side may be replaced
by $\min\{N,b(h-q)+q\}$. In particular the closure of all spans of
length at most $h$ on a given finite set of points has dimension
at most $bh$.
\end{proposition}
\begin{proof}
For the Gorenstein subschemes from Lemma~\ref{lem:reduce}, dimension
of parameters plus length is bounded by
\begin{align*}
       (b-1)(l-u)+ru+l
                 &= b(l-u)+(r+1)u\\
                 &\le b(h-q)+(r+1)q.
\end{align*}
We used the positive coefficients of $l-u$ and $u$ separately.
The fixed-support argument drops $ru$ and uses the fact that only
finitely many subsets of the prescribed points are possible.
There are only finitely many partitions involved in either case.
The closure of a finite union of constructible images has dimension
their maximum. Capping by the ambient dimension proves both
estimates. For length at most $h$ the fixed-point expression is at
most $bh$ for each length and subset.
\end{proof}

\subsection{What happens at the generic rank}

It is helpful to distinguish the generic rank threshold from any
statement about maximum rank. The following argument justifies all
uses of a generic value in this paper.

\begin{lemma}\label{lem:general}
The least $h$ for which $\CC_D(h)=V_D\dual$ is the rank of every
vector in a nonempty Zariski open subset of $V_D\dual$. On this
open ordinary cactus rank and border cactus rank agree. The same
assertion holds for reduced schemes only, and for schemes with
support in a fixed nonempty finite set whenever some length gives
the full space.
\end{lemma}
\begin{proof}
Any dense constructible subset of an irreducible variety contains
a nonempty open subset. The union of spans of schemes of length
at most $h$ is constructible as seen above. Intersect the open in
its image with the complement of the preceding proper closed locus,
using $\{0\}$ for the length-zero locus. This is again nonempty
open. In the reduced case $N$ independent point evaluations exist
since the complete embedding spans its ambient space. The remaining
case only needs the assumed finite threshold.
\end{proof}

In particular \eqref{eq:dimupper} yields $R_D\ge\lceil N/a\rceil$.
It also implies that any fixed finite set used for a general target
has generic length at least $\lceil N/b\rceil$. For the maximum
rank we must show that \emph{every} vector lies in some actual
span. A dimension estimate approaching $N$ is insufficient.

\subsection{Increasing length at a fixed point}

We will use spaces of vectors represented at costs \emph{at most} a
specified length. The following observation allows us to obtain the
exact support count and length in Theorem~\ref{th:profile}.

\begin{lemma}[Extension at a point]\label{lem:pad}
On a positive-dimensional smooth variety, a nonempty finite local
subscheme supported at $x$ is contained in another at the same point
of any larger prescribed length. A zero contribution at a prescribed
point can be represented on a reduced point there.
\end{lemma}
\begin{proof}
Let $I$ be the finite colength ideal in the local ring
$R=\OO_{X,x}$. Since $\dim R>0$ this ideal is nonzero. By Nakayama's
lemma $I/\mm_x I\ne0$. The kernel of the composite of its quotient
map with a nonzero linear form on $I/\mm_x I$ is an $R$-submodule
of $I$, thus an ideal $J$, and $I/J$ has length one. The new ideal
is still primary to the maximal ideal and defines the required
finite subscheme of $X$. Iterate, using that scheme containment
implies inclusion of linear spans. The last assertion is immediate
from the definition of a linear span.
\end{proof}

The extension need not preserve the Gorenstein property. The rank
problem permits all schemes. We used the Gorenstein condition only
to bound dimensions from above.

\section[Finite projection]{Comparing the linear system with polynomial spaces}
\label{sec:projection}

The global construction uses two maps of sheaves with opposite
directions. They need only be isomorphisms over one common open set.
The failure to be isomorphisms elsewhere leads to bounded shifts
in the degrees of the polynomial spaces.

\subsection{A separable finite projection}

\begin{lemma}\label{lem:projection}
There is a finite surjective $f:X\to\PP^r$ with
$f^*\OO_{\PP^r}(1)=L$, of degree $e$, which is \'etale over a
nonempty open subset of $\PP^r$.
\end{lemma}
\begin{proof}
The very ample system embeds $X$ in projective space. Choose $r+1$
sections with no common zero. The set of such tuples is open, by
properness of $X$, and nonempty by taking successive hyperplane
sections meeting properly until the intersection is finite and then
choosing one further hyperplane avoiding those points. These tuples
give morphisms to $\PP^r$ with the indicated pullback.

To ensure separability, fix one smooth point $x$. Separating first
jets at $x$ is an open condition on the tuple. It can be achieved
because in an affine chart of the given embedding the restricted
coordinates span the cotangent space, and one may also prescribe a
nonzero constant term. More explicitly, the tuple should map to
a basis of $L_x/\mm_x^2 L_x$. This condition meets the base-point-free
condition by irreducibility of the space of tuples. The resulting
differential at $x$ is an isomorphism.

The morphism has no positive-dimensional fibre. Such a projective
fibre would contain a curve on which the pullback of $\OO(1)$ is
trivial, contradicting ampleness. A proper quasi-finite morphism
is finite \cite{Stacks}, and its image has dimension $r$, hence
equals $\PP^r$. The differential condition gives an \'etale point
and thus an \'etale generic point, since source and target are
smooth of equal dimension. The image of the non-\'etale locus is
closed of dimension less than $r$. Over its complement the finite
map has constant degree, equal to $e$ by intersecting the pullbacks
of $r$ general hyperplanes \cite{Ful}.
\end{proof}

\subsection{Two inclusions}

Let $E=f_*\OO_X$, a coherent sheaf on $\PP^r$. It is torsion-free
of rank $e$. Indeed on an affine open a nonzero regular function
on the base pulls back to a nonzero function in the integral
extension ring, and hence acts injectively. By the projection
formula
\begin{equation}\label{eq:projformula}
                 V_D=H^0(\PP^r,E(D)).
\end{equation}

\begin{lemma}\label{lem:sandwich}
For some integer $c\ge0$ there are injections
\begin{equation}\label{eq:sandwich}
   \OO_{\PP^r}(-c)^{\oplus e}\xrightarrow{\ \iota\ }
       E\xrightarrow{\ \rho\ }\OO_{\PP^r}(c)^{\oplus e}
\end{equation}
which are both isomorphisms over a common nonempty open $U$ on
which $f$ is finite \'etale.
\end{lemma}
\begin{proof}
Choose $c$ large enough that $E(c)$ and $E\dual(c)$ are generated
by global sections, using Serre's global generation theorem
\cite{Har}. Choose $e$ sections of the first sheaf forming a basis
at the generic point and do the same for the second. This gives
the displayed maps, each generically an isomorphism. A kernel would
be a torsion subsheaf of a torsion-free sheaf, so both are injective.
Remove the closed supports of the cokernels and shrink to the
\'etale open of Lemma~\ref{lem:projection}.
\end{proof}

The two maps may be chosen independently. In particular,
$\rho\iota$ need not be scalar. We require no algebra structure on
the outer terms of \eqref{eq:sandwich} and impose no multiplicative
condition on either map.

For $D\ge c$, taking global sections gives
\begin{equation}\label{eq:Nsand}
               e H_{D-c+1}\le N\le e H_{D+c+1}.
\end{equation}
In particular
\[
                    N=\frac{e}{r!}D^r+O_{X,L}(D^{r-1}).
\]
The same calculation shows that $N-eH_{D-c+1}=O_{X,L}(D^{r-1})$.
This elementary estimate will suffice for all dimension errors.

\subsection{Interpolation on full fibres}

A jet of length parameter $s$ at a smooth point means restriction
to the subscheme cut out by $\mm^s$. Its vector space of sections
has dimension $H_s$ after trivializing the line bundle. We use
the convention that $s=0$ means no condition. The highest Taylor
degree visible is $s-1$ for $s\ge1$.

\begin{lemma}[Transfer of interpolation]\label{lem:transfer}
Let $B\subset U$ be any finite subscheme of the base. If $D\ge c$
and
\[
    H^0(\PP^r,\OO(D-c))\longrightarrow H^0(B,\OO(D-c)|_B)
\]
is surjective, then so is
\[
                V_D\longrightarrow H^0(f^{-1}B,L^D|_{f^{-1}B}).
\]
If instead restriction of $H^0(\PP^r,\OO(D+c))$ to $B$ is
injective, then restriction of $V_D$ to $f^{-1}B$ is injective.
\end{lemma}
\begin{proof}
By finiteness of $f$ and the projection formula, the target on $X$
identifies with $H^0(B,E(D)|_B)$. This follows directly by taking
the quotient of a finite module by the extended ideal of $B$.
Use the commutative diagram
\[
\begin{array}{ccccc}
 H^0(\OO(D-c))^{\oplus e} &\to& V_D
      &\to& H^0(\OO(D+c))^{\oplus e}\\
 \downarrow &&\downarrow&&\downarrow\\
 H^0(\OO(D-c)|_B)^{\oplus e}&\to& H^0(E(D)|_B)
      &\to& H^0(\OO(D+c)|_B)^{\oplus e}.
\end{array}
\]
Both lower maps are isomorphisms and both upper maps injective.
Surjectivity of the left vertical arrow gives the first statement.
Injectivity of the right vertical arrow gives the second.
\end{proof}

For a closed point $p\in U$ its fibre $F_p$ consists of $e$ distinct
points. A jet of length parameter $s$ at $p$ pulls back to the
disjoint union of the jets of the same parameter at the points in
$F_p$. This follows from the \'etale identification of the completed
local rings with the same residue field. Thus the transfer lemma
applies even when the required orders vary from one fibre to the
next. There is no need to choose a Zariski-local labeling of all
the sheets of the cover.

\begin{corollary}\label{cor:onefibre}
For $p\in U$ restriction of $V_D$ to jets of parameter $s$ on all
of $F_p$ is
\begin{enumerate}
\item surjective for $0\le s\le D-c+1$ when $D\ge c$,
\item injective for $s\ge D+c+1$.
\end{enumerate}
\end{corollary}
\begin{proof}
In affine coordinates with $p$ the origin, sections of
$\OO(d)$ are polynomials of total degree at most $d$. Modulo the
$s$th power of the maximal ideal their map is surjective for
$s\le d+1$ and injective for $s\ge d+1$. Apply
Lemma~\ref{lem:transfer}.
\end{proof}

\subsection{A useful version for coherent twists}

We record the following variant to clarify the uniformity in the
degree parameter. If $M$ is any fixed invertible sheaf on $X$,
then $f_* M$ is again torsion-free of rank $e$. This follows at
the generic point from one-dimensionality over $k(X)$ and locally
from injectivity of multiplication by a nonzero base function on an
invertible module. The proof of Lemma~\ref{lem:sandwich} gives two
inclusions with the same form and possibly a larger $c$. All the
interpolation conclusions hold for $M\otimes L^D$, replacing $V_D$
throughout. For finitely many such sheaves one may take a common
$c$ using global generation for all sufficiently large twists and
a common open by finite intersection. We will return to this point
in Section~\ref{sec:extensions}.

\section[Fixed supports]{Spanning schemes on a fixed fibre}
\label{sec:fixed}

\subsection{Local cost of a Taylor functional}

Fix $x\in X$ and identify
$\OO_{X,x}/\mm_x^s$ with $T_{r,s}$ when $s>0$. A local
trivialization of $L^D$ identifies its sections there with the same
space. A linear functional on this space maps to $V_D\dual$ by
restriction followed by evaluation. Its kernel as a linear form
need not be an ideal. Taking the pairing radical as in
\eqref{eq:pair} gives an ideal and hence an actual finite scheme
at $x$ through which the functional factors.

Define the integer
\[
       B_r(d)=
       \begin{cases}
       H_t+H_{t+1}&d=2t,\\
       2H_{t+1}&d=2t+1
       \end{cases}
       \qquad(d\ge0).
\]
By Lemma~\ref{lem:localrank}, every functional on the coefficients
through degree $d$ can be represented by a scheme of length at most
$B_r(d)$, including the zero functional using an empty scheme.
The binomial formulas give
\begin{equation}\label{eq:Br}
             B_r(d)=\frac{1}{b}H_{d+1}+O_r((d+1)^{r-1}).
\end{equation}
This bound holds irrespective of the rank of the global evaluation
map at $x$.

\begin{proposition}[Every vector]\label{prop:fixed}
Let $F=F_p$ for any one $p\in U$. Every $v\in V_D\dual$ lies in
the affine span of a scheme supported in $F$ with length at most
$e B_r(D+c)$. For nonzero contributions at the individual points
the schemes can be chosen Gorenstein.
\end{proposition}
\begin{proof}
At the $e$ points take jets of parameter $D+c+1$. By
Corollary~\ref{cor:onefibre} the restriction of $V_D$ is injective.
Its dual is surjective. Lift $v$ to the direct sum of the dual jet
spaces, and use \eqref{eq:pair} at each point separately. Taking
the disjoint union represents $v$, with total length at most the
sum of the local bounds. Vanishing contributions may be omitted.
\end{proof}

Comparing \eqref{eq:Br} and \eqref{eq:Nsand} proves the asserted
$N/b+O_{X,L}(D^{r-1})$ bound with no logarithmic factor. For $D<c$
the fixed-support result itself remains valid, and the finitely many
values of $D$ may be absorbed by increasing the constant. Together
with Proposition~\ref{prop:dimupper} this proves both the fixed-fibre
claim and the maximum-rank estimate for $r\ge3$ in
Theorem~\ref{th:rank}.

\subsection{Linear spaces inside the actual union of spans}

Write $W_s(F)\subset V_D\dual$ for the image of the dual restriction
to all jets of parameter $s$ on $F$, with $W_0(F)=0$.
For $s\le D-c+1$ the dimension is $eH_s$. Every vector in that
linear space is represented using total length at most $e B_r(s-1)$
when $s\ge1$. It is useful that the entire vector space is in the
actual union. We will add moving evaluations to it in the next
part of the proof.

\begin{lemma}[Choice of Taylor order]\label{lem:round}
For $D\ge c$ and an integer $M\ge0$, choose the largest integer
$t\ge0$ satisfying
\begin{equation}\label{eq:choose}
             2t\le D-c,\qquad e(c_t-1)\le M.
\end{equation}
For $s=2t+1$ and $w=\dim W_s(F)=e S_t$ we have
\[
               w\ge\min\{N,bM\}-C_{X,L}D^{r-1}.
\]
If $2(t+1)\le D-c$ then also
\[
              |w-bM|\le C_{X,L}(M+1)^{1-1/r}.
\]
\end{lemma}
\begin{proof}
There is always the choice $t=0$. If $2(t+1)>D-c$, then $s$ equals
$D-c$ or $D-c+1$, and $eH_s=N+O_{X,L}(D^{r-1})$.
Otherwise maximality gives
\[
               e(c_t-1)\le M<e(c_{t+1}-1).
\]
Equation~\eqref{eq:round} bounds $|eS_t-bM|$ by a constant times
$e(t+1)^{r-1}$. The inequality $e(c_t-1)\le M$ implies
$t+1=O_{X,L}((M+1)^{1/r})$. Also $t\le D$, which gives the
uniform error.
\end{proof}

\begin{corollary}[Dimension at fixed sites]\label{cor:fixed}
Let $\CC_D^F(h)$ be the closure of the union of spans of schemes
of length at most $h$ supported in $F$. Uniformly for $h\ge1$,
\[
       0\le\min\{N,bh\}-\dim\CC_D^F(h)
                         \le C_{X,L} D^{r-1}.
\]
The lower dimension estimate is witnessed by a linear space of
vectors of actual rank at most $h$ with support in $F$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:round} to $M=h-e$ if $h\ge e$. By construction
$e c_t\le h$, and changing $b(h-e)$ to $bh$ costs at most the
constant $be$. For $h<e$ or $D<c$ the right side can be made large
enough independently of $h$ by the ambient dimension bound for
the finitely many small $D$. The opposite inequality follows from
Proposition~\ref{prop:dimupper}.
\end{proof}

\section[Monomial interpolation]{Double points outside one large jet}
\label{sec:lattice}

The next step makes it possible to count moving simple points and
thickenings at the same time. On $\PP^r$ we want a jet of parameter
$s$ at one distinguished point and double points at many others.
After removing the monomials of total degree below $s$, there is a
uniform way to use almost all the remaining monomials. We give the
details since the order $s$ is unbounded and we need a determinant
valid after reduction modulo every prime.

\subsection{A partition of the integer lattice}

Let $\mathbf e_i$ be the standard basis of $\ZZ^r$ and set
\[
 T=\{0,\mathbf e_1,\ldots,\mathbf e_r\},\quad
 \sigma(v)=\sum_{i=1}^r i v_i\pmod{r+1},\quad
 \Lambda=\ker\sigma .
\]
The expression $\sigma$ takes its values in the additive group
$\ZZ/(r+1)\ZZ$. Its definition is combinatorial.

\begin{lemma}\label{lem:tile}
The translates $c+T$, $c\in\Lambda$, partition $\ZZ^r$. There
are integer affine functions $A_c$ on the lattice such that
\[
                  A_c(v)< A_{c'}(v)
       \quad\text{if }v\in c+T,\quad c'\in\Lambda,\ c'\ne c .
\]
\end{lemma}
\begin{proof}
The restriction of $\sigma$ to $T$ is a bijection onto the residue
classes. Thus every $v$ has a unique expression as a lattice centre
$c\in\Lambda$ plus a member of $T$. On integral vectors put
\[
 P(w)=\sum_i w_i^2+\left(\sum_i w_i-1\right)^2 .
\]
Its least possible value is one, attained exactly on $T$. Indeed
the $r+1$ integers being squared cannot all vanish. If precisely
one has absolute value one and the rest vanish, then either $w=0$
or a single coordinate is one, with all others zero. Define
\[
                         A_c(v)=P(v-c)-P(v).
\]
The quadratic terms in $v$ cancel. For a point of $c+T$, equality at
the minimum for any other centre would put it in two translates.
\end{proof}

The affine constant in $A_c$ is needed to state strict comparison.
It will be harmless in a determinant with exactly $r+1$ rows for
each centre. In that determinant all assignments give the same sum
of affine constants.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.57]
\foreach \i in {0,...,10}{
 \foreach \j in {0,...,10}{
   \pgfmathtruncatemacro{\ij}{\i+\j}
   \pgfmathtruncatemacro{\cc}{mod(\i+2*\j,3)}
   \ifnum\ij<11
    \ifnum\ij<3
      \fill[deep!25] (\i,\j) circle (2.2pt);
    \else
      \fill[deep!45] (\i,\j) circle (2pt);
    \fi
   \fi
   \ifnum\cc=0
    \ifnum\ij>2
     \ifnum\ij<10
      \draw[fill=jade!12,draw=jade,line width=.7pt]
              (\i,\j)--++(1,0)--++(-1,1)--cycle;
     \fi
    \fi
   \fi
 }}
\foreach \i in {0,...,10}{
 \foreach \j in {0,...,10}{
   \pgfmathtruncatemacro{\ij}{\i+\j}
   \pgfmathtruncatemacro{\cc}{mod(\i+2*\j,3)}
   \ifnum\cc=0
    \ifnum\ij>2
     \ifnum\ij<10
      \fill[deep] (\i,\j) circle (3pt);
      \fill[jade] (\i+1,\j) circle (2.3pt);
      \fill[jade] (\i,\j+1) circle (2.3pt);
     \fi
    \fi
   \fi
 }}
\draw[->,deep] (-.5,-.5)--(11,-.5) node[right] {$v_1$};
\draw[->,deep] (-.5,-.5)--(-.5,11) node[above] {$v_2$};
\draw[deep,dashed] (-.2,10.4)--(10.4,-.2);
\draw[deep!65,dotted] (-.2,2.7)--(2.7,-.2);
\end{tikzpicture}
\caption{The exponent set for $r=2$, $s=3$ and $d=10$. Each triangle
marks three monomials assigned to a double point. The partition is a
partition of lattice points. No assertion about a triangulation of
the real region is needed.}
\label{fig:tile}
\end{figure}

\subsection{The interpolation determinant}

For integers $0\le s\le d+1$ put
\[
          \Omega_{s,d}=\{v\in\NN^r:s\le |v|\le d\},
   \qquad W_{s,d}=\Span_k\{z^v:v\in\Omega_{s,d}\}.
\]
Here $\NN$ contains zero. These are the affine polynomials of degree
at most $d$ vanishing to order at least $s$ at the origin. Let
$\mathcal B$ be any finite set of centres in $\Lambda$ with
$c+T\subset\Omega_{s,d}$ for every $c\in\mathcal B$. Write
$A_c(v)=a_c\cdot v+\delta_c$ with integral coefficients.

\begin{proposition}[Unimodular minors]\label{prop:minor}
At $|\mathcal B|$ general points in the affine torus the map from
$W_{s,d}$ to the value and first derivative at each point is
surjective. The monomials in $\bigcup_{c\in\mathcal B}(c+T)$
already give a square invertible minor.
\end{proposition}
\begin{proof}
For a torus point $p$ use the functionals
\[
        g\longmapsto g(p),\qquad
        g\longmapsto p_i\,(\partial g/\partial z_i)(p)
                      \quad(1\le i\le r).
\]
The factors $p_i$ are units. These functionals give coordinates
on the first jet in every characteristic, as expansion modulo the
square of the maximal ideal uses only first derivatives.

Introduce an indeterminate $\tau$. Specialize the point indexed by
$c$ to $p_c=(\tau^{a_{c,1}},\ldots,\tau^{a_{c,r}})$ over the
Laurent series field $k((\tau))$. The column indexed by $v$ in
the row block $c$ becomes
\[
                      \tau^{a_c\cdot v}
                       (1,v_1,\ldots,v_r)^{\mathsf T}.
\]
One may equivalently multiply the row block by
$\tau^{\delta_c}$, so that its exponent is $A_c(v)$. This only
shifts the full determinant by a fixed power of $\tau$.

Expand the square determinant according to assignments of $r+1$
columns to each row block. By Lemma~\ref{lem:tile}, every column has
a unique preferred block, and assigning each to its preferred block
uses exactly the required number of columns in every block. Any
assignment that changes a block for even one column strictly increases
the exponent sum. Thus the coefficient of the lowest possible power
is, up to sign, the product of the determinants
\[
              \det\big[(1,v)^{\mathsf T}\big]_{v\in c+T}.
\]
Subtracting the column of $c$ from the others gives determinant
one for the indicated natural ordering. In particular the lowest
coefficient is nonzero in $k$.

The original determinant is a regular function of the points on the
torus and cannot be identically zero. Its nonvanishing locus is
dense open. We may intersect it with the open of distinct points
and any prescribed nonempty open for the individual points.
\end{proof}

This proof uses inequalities on integers before taking coefficients
in $k$. A separation proved by a nonzero real determinant could
fail in finite characteristic. Here the last determinant is a unit
over $\ZZ$.

\subsection{The unused boundary}

\begin{lemma}\label{lem:boundary}
For each $0\le s\le d+1$ and $d\ge0$, let $B(s,d)$ be the number
of centres whose whole translate belongs to $\Omega_{s,d}$.
Then
\begin{equation}\label{eq:boundary}
        0\le H_{d+1}-H_s-(r+1)B(s,d)
                    \le C_r(d+1)^{r-1}.
\end{equation}
\end{lemma}
\begin{proof}
The first inequality follows from disjointness. If $v\in\Omega_{s,d}$
has every coordinate positive and $s+1\le |v|\le d-1$, its centre
is either $v$ or $v-\mathbf e_i$. Every point of its translate
therefore has nonnegative coordinates and total degree between $s$
and $d$. Any uncovered $v$ has at least one coordinate zero, or
total degree $s$ or $d$. There are at most
$r\binom{d+r-1}{r-1}$ vectors of the first kind. Each of the two
degree layers contributes at most $\binom{d+r-1}{r-1}$ vectors
when nonempty. This proves the estimate, including the case of an
empty exponent set.
\end{proof}

\begin{corollary}[One large jet and double points]\label{cor:mixedbase}
Fix a point $p$ of $\PP^r$ and $0\le s\le d+1$. For any
$0\le u\le B(s,d)$ and $u$ general additional points, the
restriction map of sections of $\OO(d)$ to the jet of parameter $s$
at $p$ and the jets of parameter two at the $u$ other points is
surjective.
\end{corollary}
\begin{proof}
Move $p$ to the origin in an affine chart. Restriction to the jet
at $p$ is surjective. Its kernel is $W_{s,d}$. Choose any $u$ complete
translates and apply Proposition~\ref{prop:minor} to prescribe
the remaining first-order data inside the kernel. If $u=0$ only
the first restriction is needed.
\end{proof}

\subsection{Lifting the mixed conditions}

Fix $p\in U$ as in Section~\ref{sec:projection}, and take $F=F_p$.
Let $D\ge c$, $d=D-c$ and $0\le s\le d+1$. The transfer lemma
and Corollary~\ref{cor:mixedbase} allow us to choose $B(s,d)$
distinct additional points of $U$ with all their fibres disjoint
from $F$ and from one another. Put
\[
                     M_s=e B(s,d),\qquad w_s=eH_s .
\]
For all points over the additional base points, the first-jet
conditions are independent, even after imposing the jets on $F$.
In particular \emph{any} number $m'$ of the additional points
upstairs, $0\le m'\le M_s$, may be retained. One can simply discard
the other coordinates in a surjective restriction map. This observation
avoids a congruence restriction modulo $e$ in the number of simple
points.

\begin{proposition}[Independent spaces on $X$]\label{prop:mixed}
For every $D\ge c$ and $0\le s\le D-c+1$ the preceding construction
gives a set of $M_s$ points $x_i$ of $X\setminus F$ such that the
sum
\[
         W_s(F)+\sum_{i=1}^{M_s}
         \Span_D\big(\spec(\OO_{X,x_i}/\mm_{x_i}^2)\big)
\]
is direct and has dimension $w_s+(r+1)M_s$. Moreover
\begin{equation}\label{eq:residual}
              0\le N-w_s-(r+1)M_s\le C_{X,L}D^{r-1}.
\end{equation}
\end{proposition}
\begin{proof}
The direct sum assertion is dual to the restriction surjectivity.
For the bound, subtract the independent conditions from
$eH_{D-c+1}$ using Lemma~\ref{lem:boundary} and then apply
\eqref{eq:Nsand}. All constants are independent of $s$.
\end{proof}

The points chosen by whole fibres can be special in the space of
all point tuples. This does not harm the dimension argument. We
next explain how to allow each point to vary independently once
a single such tuple is found.

\section[Secant dimensions]{Moving evaluations and generic rank}
\label{sec:secants}

\subsection{A differential bound in all characteristics}

For a smooth point $x$ choose a local trivialization of $L^D$.
Write $\epsilon(y)$ for the corresponding evaluation functional at
a point $y$ of the trivializing open. Consider the map
$(\lambda,y)\mapsto\lambda\epsilon(y)$ on the product of the
punctured scalar line with this open. Its differential at $(1,x)$
has image exactly
\[
          \mathcal T_D(x)=
          \Span_D(\spec(\OO_{X,x}/\mm_x^2)).
\]
Indeed the scalar derivative gives evaluation and the derivatives
in the base directions give the first-order coefficients, as seen
in any system of regular parameters. A change of trivialization adds
multiples of evaluation and scales by a unit. Thus this space of
directions is intrinsic.

\begin{lemma}[Differentiating a sum]\label{lem:diff}
Let $W\subset V_D\dual$ be a linear subspace. Fix distinct points
$x_1,\ldots,x_m$ in a prescribed nonempty open of $X$. Consider the
family of vectors consisting of one element of $W$ plus $m$ scalar
multiples of point evaluations at distinct points in that open.
The closure of this family has dimension at least
\[
                      \dim\left(W+\sum_{i=1}^m\mathcal T_D(x_i)\right).
\]
If the sum fills $V_D\dual$, the family contains a nonempty open
subset there.
\end{lemma}
\begin{proof}
Use a separate trivializing open about each $x_i$ and allow the
points to vary independently on their product with the diagonals
removed. The source of the sum map is the product of this open with
$W$ and the $m$ nonzero coefficient lines. It is smooth and
irreducible. At any point over the given tuple with coefficients
one, its differential has image the indicated sum.

For completeness, consider a morphism from a smooth irreducible
variety to an affine space. The rank of its differential at a point
is bounded by the generic differential rank since the relevant minor
is regular in local coordinates and nonvanishing is open. The
generic rank is bounded by the dimension of the image closure.
Indeed the coordinate differentials factor at the generic point
through the differentials of the function field of this closure,
tensored with the function field of the source. The former vector
space over its own field has dimension the transcendence degree,
since $k$ is perfect. See \cite{Mat,Stacks} for the field
differential criterion. No injectivity of the induced map on
differentials is required. The dimension assertion follows.
Surjectivity of the differential gives a dense image, and
constructibility gives the last statement.
\end{proof}

For applications here one could also choose a maximal independent
set of target coordinates in the differential and use smoothness of
the resulting projection at the chosen source point. In particular
the lower bound never requires that a possibly inseparable addition
map have differential rank equal to the dimension of its image.

\subsection{Ordinary secants}

Let $\Sigma_D(q)$ denote the affine cone over the ordinary $q$th secant
variety, the closure of the spans of $q$ distinct points. This is
$\CC_D(q,q)$.

\begin{proposition}\label{prop:ordinary}
Uniformly for $q\ge1$ one has
\[
           0\le\min\{N,(r+1)q\}-\dim\Sigma_D(q)
                                \le C_{X,L}D^{r-1}.
\]
The generic ordinary rank is $N/(r+1)+O_{X,L}(D^{r-1})$.
\end{proposition}
\begin{proof}
The upper bound on dimension counts the positions and coefficients.
For $D\ge c$, take $s=0$ in Proposition~\ref{prop:mixed}. Use
$\min\{q,M_0\}$ of its points and $W=0$ in Lemma~\ref{lem:diff}.
The dimension is at least $(r+1)\min\{q,M_0\}$, since extra points
can be assigned coefficient zero. Equation~\eqref{eq:residual} gives
the estimate.

For the rank assertion take all $M_0$ points and set
\[
                     R=N-(r+1)M_0.
\]
If any directions remain, choose a fresh point whose evaluation is
outside the sum of the tangent spaces and previously chosen
evaluations. Such a point exists because the nonempty open obtained
by removing a finite set still spans $V_D\dual$. To see the latter
claim, a section annihilating all its evaluations would vanish on a
dense open and hence everywhere. Repeat until $R$ evaluations have
been chosen. The differential of the sum map at the enlarged tuple
now has full rank. Lemma~\ref{lem:diff} gives a dense constructible
family of actual sums with $M_0+R$ terms. Since $R=O_{X,L}(D^{r-1})$,
this count proves the assertion together with the upper dimension
bound. As before, finitely many small $D$ can be absorbed in the
constant.
\end{proof}

The last paragraph is needed even though the first estimate is
uniform in $q$. A lower bound of $N-O(D^{r-1})$ on dimension, by
itself, would leave open whether the union is dense. We next give
the familiar sharper statement using the theorem of Alexander and
Hirschowitz.

\begin{corollary}[Ordinary rank in sufficiently high degree]
\label{cor:AH}
For $D$ sufficiently large depending on $X,L$, the dimension of
$\Sigma_D(q)$ is exactly $\min\{N,(r+1)q\}$ for all $q$. The
generic ordinary rank is $\lceil N/(r+1)\rceil$.
\end{corollary}
\begin{proof}
Apply \cite[Theorem 1.1]{AH} with the fixed additional line bundle
trivial and the multiplicity bound two. The hypotheses hold since
$X$ is smooth, integral and projective over the algebraically closed
field $k$ and $L$ is ample. The restriction of sections to general
double points has maximal rank. The sum of the corresponding
first-jet spaces then has dimension $\min\{N,(r+1)q\}$.
Lemma~\ref{lem:diff} and the parameter count give equality.
Use Lemma~\ref{lem:general} for generic rank.
\end{proof}

The argument for Theorems~\ref{th:rank} and \ref{th:profile}
does not depend on this sharper external result. It is useful for
identifying the exact generic value in small dimension.

\subsection{When ordinary secants suffice}

\begin{corollary}\label{cor:small}
For a smooth surface or threefold and every sufficiently large $D$,
\[
      \dim\CC_D(h)=\min\{N,(r+1)h\}\quad(h\ge1),\qquad
      R_D=\left\lceil\frac{N}{r+1}\right\rceil .
\]
\end{corollary}
\begin{proof}
Here $b\le r+1$. The upper dimension bound of
Proposition~\ref{prop:dimupper} is attained by
$\Sigma_D(h)\subset\CC_D(h)$, by Corollary~\ref{cor:AH}.
Apply Lemma~\ref{lem:general}.
\end{proof}

Equality of dimensions is weaker than equality of closed loci.
On a smooth surface one can further use smoothability. We include
the argument to clarify how the ranks are compared when restriction
to a limiting scheme loses rank.

\begin{proposition}[Surface spans]\label{prop:surfaces}
For a smooth integral projective surface,
$\CC_D(h)=\Sigma_D(h)$ for every $h,D$. Thus for any vector the
border cactus rank equals the ordinary border rank. The estimate on
maximum actual cactus rank provided here is
\[
                      \lceil N/3\rceil\le
       \max_v\crk_D(v)\le N/2+O_{X,L}(D).
\]
\end{proposition}
\begin{proof}
By the theorem on the Hilbert scheme of points on a smooth surface
\cite[Theorem 2.4 and its proof]{Fog}, the open locus of distinct reduced points is dense
in $\hilb^h(X)$. On the total space of the rank-$h$ dual evaluation
bundle of Section~\ref{sec:upper}, the preimage of that open locus
is dense since a vector bundle projection is open. The image of the
whole bundle is therefore contained in the closure of the image over
the reduced locus, by continuity. This holds even if the evaluation
map drops rank. Lengths less than $h$ are included by adding distinct
points with zero coefficient. The reverse inclusion of closures is
immediate. The maximum bounds follow respectively from
Propositions~\ref{prop:dimupper} and \ref{prop:fixed}.
\end{proof}

The same continuity argument applies on every smooth variety when
one considers just schemes belonging to the closure of the reduced
locus. We will use this fact in higher dimensions, without assuming
smoothability of any punctual family.

\section[The profile]{Combining support and length}
\label{sec:proofprofile}

\subsection{The witnesses at exact length}

Fix $D\ge c$ and $e\le q\le h$. The quantity
\[
                                 M=h-q
\]
measures the length available after placing one reduced point at
each support site. Choose $t$ as in \eqref{eq:choose} and put
$s=2t+1$. Reserve the $e$ points of $F$ for the space $W_s(F)$.
The number of additional free sites is $q-e$.

\begin{lemma}\label{lem:combined}
With $w_s$ and $M_s$ as in Proposition~\ref{prop:mixed},
\[
             \dim\CC_D(h,q)\ge
                           w_s+(r+1)\min\{q-e,M_s\}.
\]
The same lower estimate holds if we insist that the support include
the specified fibre $F$.
\end{lemma}
\begin{proof}
Set $m'=\min\{q-e,M_s\}$. Use the first $m'$ independent points of
Proposition~\ref{prop:mixed} and take $W=W_s(F)$ in
Lemma~\ref{lem:diff}, keeping the moving points off the fibre. We
obtain a family of dimension at least $w_s+(r+1)m'$.

Each vector in that family comes from a scheme of the required
length and support count. To verify this assertion, first represent
its $W_s(F)$ part on the $e$ points using at most $c_t$ units at
each, by Lemma~\ref{lem:localrank}. A vanishing component is placed
on the reduced point, which costs one and is allowed since $c_t\ge1$.
Add $m'$ moving points with their coefficients. Then use fresh
points with zero coefficient to bring the support count to $q$.
The total length used is at most
\[
                        e c_t+q-e
                         =q+e(c_t-1)\le h.
\]
Increase the length at one of the fixed points to reach $h$ by
Lemma~\ref{lem:pad}. The operations only enlarge the span. Thus
the family before taking closure already has the required witnesses.
\end{proof}

\subsection{Proofs of the dimension and rank formulas}

\begin{proof}[Proof of Theorem~\ref{th:profile}]
The upper bound is \eqref{eq:dimupper}. For the lower bound,
if $q-e\ge M_s$, Lemma~\ref{lem:combined} and
\eqref{eq:residual} give at least $N-O_{X,L}(D^{r-1})$.
If $q-e<M_s$, Lemma~\ref{lem:round} instead gives at least
\[
         \min\{N,b(h-q)\}+(r+1)(q-e)-O_{X,L}(D^{r-1}).
\]
For nonnegative $x,y$, $\min\{N,x\}+y\ge\min\{N,x+y\}$.
It follows that the second expression is at least
$U_D(h,q)-O_{X,L}(D^{r-1})$, since $(r+1)e$ is constant.
The finitely many degrees below $c$ are harmless.

For unrestricted support the maximum of the upper bounds for all
lengths at most $h$ is no greater than $\min\{N,ah\}$. If $r+1\ge b$,
take $q=h$ and use Proposition~\ref{prop:ordinary}. For $b>r+1$
use Corollary~\ref{cor:fixed}, which also covers $h<e$. This proves
the dimension statement in all cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rank}]
The dimension bound gives $R_D\ge\lceil N/a\rceil$. Generic equality
between the actual and border cactus ranks is
Lemma~\ref{lem:general}. When $b\ge r+1$ apply the actual
representation of Proposition~\ref{prop:fixed} to every vector,
giving both the generic and maximum estimates. When $b<r+1$ use the
generic ordinary rank bound in Proposition~\ref{prop:ordinary}
for the generic upper estimate. The fixed-support statement and
its numerical bound follow from \eqref{eq:Br} and
Proposition~\ref{prop:fixed} in every dimension.
\end{proof}

\subsection{A smaller error below saturation}

The error in the lower bound on dimension has two sources. One is
rounding a Taylor order. The other is the loss at the boundary of
the monomial region. When the desired dimension is bounded away
from $N$ by a sufficiently large multiple of $D^{r-1}$, the second
loss simply reduces the available reserve of double points.

\begin{proposition}\label{prop:smallerror}
For some constant $C=C_{X,L}$, if $e\le q\le h$ and
\[
                    b(h-q)+(r+1)q\le N-CD^{r-1},
\]
then
\[
 0\le b(h-q)+(r+1)q-\dim\CC_D(h,q)
                         \le C (h-q+1)^{1-1/r}.
\]
\end{proposition}
\begin{proof}
Increase $C$ so small degrees are excluded. Use the same $M,t,s$
as in Lemma~\ref{lem:combined}. If $2(t+1)>D-c$, then $eS_t$
differs from $N$ by $O_{X,L}(D^{r-1})$. By \eqref{eq:round} and
$e(c_t-1)\le M$ we get $bM\ge N-O_{X,L}(D^{r-1})$, excluded by
the hypothesis with $C$ large. Hence the second estimate in
Lemma~\ref{lem:round} applies to $w_s$. In particular
\[
             w_s+(r+1)(q-e)
                \le bM+(r+1)q+O_{X,L}(D^{r-1}).
\]
Enlarge $C$ to dominate this error and that of \eqref{eq:residual}.
Then $q-e\le M_s$. The first-jet contribution in
Lemma~\ref{lem:combined} is therefore the full $(r+1)(q-e)$.
The rounding error and the constant $(r+1)e$ give the claimed
bound.
\end{proof}

In particular, for $r\ge4$ and $h\ge e$ with $bh\le N-CD^{r-1}$,
the difference $bh-\dim\CC_D(h)$ is at most $O_{X,L}(h^{1-1/r})$,
by taking $q=e$. This estimate remains informative when $h$ grows
slowly compared with $D$.

\section[Support thresholds]{Generic length at fixed support count}
\label{sec:thresholds}

A dimension estimate with a uniform error need not by itself give
the length at which dominance occurs. Here the interpolation argument
also controls this finer question. For $q\ge1$ put
\[
       R_D(q)=\min\{h\ge q:\CC_D(h,q)=V_D\dual\}.
\]
This minimum exists. Indeed, at one smooth point the Taylor
restrictions eventually separate every section of $V_D$, since
the intersection of all powers of the maximal ideal of its local
ring is zero and $V_D$ is finite-dimensional. The corresponding
full jet scheme spans the dual, and we may add fresh support points.
The extension lemma and constructibility show that $R_D(q)$ is the
least length at which a general vector belongs to an actual span
on exactly $q$ points.

\begin{theorem}[Generic support threshold]\label{th:qthreshold}
For every $q\ge e$,
\begin{equation}\label{eq:qthreshold}
  0\le R_D(q)-\left(q+\frac{[N-(r+1)q]_+}{b}\right)
                   \le C_{X,L}D^{r-1},
\end{equation}
where $[x]_+=\max\{0,x\}$. The upper bound still holds when the
support is required to contain a fixed fibre $F$ as in
Proposition~\ref{prop:fixed}.
\end{theorem}

\begin{proof}
The dimension upper bound \eqref{eq:dimupper} and $h\ge q$ give the
first inequality. In the proof of the other inequality, let $D\ge c$
and use the constant in \eqref{eq:residual}. Choose a positive
integer $J=O_{X,L}(D^{r-1})$ so large that for every possible
$s\le D-c+1$ we have
\begin{equation}\label{eq:J}
               N-w_s-(r+1)M_s\le J.
\end{equation}
Require also that for the largest odd $s\le D-c+1$ we have
$w_s\ge N-J$, possible by \eqref{eq:Nsand}.

First suppose $e\le q<e+J$. Use Proposition~\ref{prop:fixed} and
fill out all $e$ sites, if necessary putting a reduced point at a
site with zero contribution. The length needed is at most
$e B_r(D+c)$, since $B_r(D+c)\ge1$. Add $q-e$ fresh reduced points.
The cost is at most
\[
              q+N/b+O_{X,L}(D^{r-1})
           \le q+[N-(r+1)q]_+/b+O_{X,L}(D^{r-1}),
\]
where the final comparison uses $q=O_{X,L}(D^{r-1})$. Extend to a
common integer length by Lemma~\ref{lem:pad}.

Suppose now $q\ge e+J$. Set $m=q-e-J$. We reserve $J$ support
points for completing a differential to full rank. Choose the
smallest odd $s=2t+1$ in $[1,D-c+1]$ for which
\begin{equation}\label{eq:thresholds}
                         w_s\ge N-(r+1)m-J.
\end{equation}
Existence follows from the second property of $J$. If $s>1$,
minimality and \eqref{eq:round} bound the overshoot by
$O_{X,L}(D^{r-1})$. If $s=1$, $w_s=e$. In both cases
\[
              w_s\le [N-(r+1)q]_++O_{X,L}(D^{r-1}).
\]
Here we used
$N-(r+1)m-J=N-(r+1)q+(r+1)e+rJ$.

Combine $W_s(F)$ with the independent tangent spaces at
$m'=\min\{m,M_s\}$ points from Proposition~\ref{prop:mixed}. The
remaining dimension is
\[
                          R=N-w_s-(r+1)m'.
\]
It lies between zero and $J$ by \eqref{eq:thresholds} when $m'=m$
and by \eqref{eq:J} when $m'=M_s$. Use $R$ fresh points with
evaluations independent modulo the combined space, as in the proof
of Proposition~\ref{prop:ordinary}. We now have a sum map with
surjective differential. Its image contains a nonempty open by
Lemma~\ref{lem:diff}. The number of sites used is at most
$e+m'+R\le q$. Include $F$ and complete the support count as in
Lemma~\ref{lem:combined}. The common length needed is at most
\[
     q+e(c_t-1)
      \le q+\frac{w_s}{b}+O_{X,L}(D^{r-1})
      \le q+\frac{[N-(r+1)q]_+}{b}+O_{X,L}(D^{r-1}).
\]
This proves the bound with the fixed inclusion of $F$. For the
finitely many degrees below $c$, the first construction with
Proposition~\ref{prop:fixed} works for all $q$ at a bounded
additional cost.
\end{proof}

\subsection{Consequences of the formula}

The leading expression in \eqref{eq:qthreshold} is linear up to the
ordinary rank scale and has slope
\[
                           1-\frac{r+1}{b}
\]
there. Thus the same operation of prescribing more support sites
has opposite effects on surfaces and on varieties of dimension at
least four.

\begin{corollary}\label{cor:cap}
For $Q\ge e$ let $R_D^{\le Q}$ be the generic length when at most
$Q$ distinct support points are permitted. Then
\begin{align*}
  R_D^{\le Q}
   &=
   \begin{cases}
      \max\{N/3,(N-Q)/2\}+O_{X,L}(D),& r=2,\\
      N/b+O_{X,L}(D^{r-1}),& r\ge3.
   \end{cases}
\end{align*}
The constants are independent of $Q$.
\end{corollary}
\begin{proof}
The generic threshold for a finite union is the least threshold of
the individual conditions, since a finite union of proper closed
subsets cannot cover a vector space. In dimension two
\eqref{eq:dimupper} gives $N\le2h+q$ whenever the union for a
specified pair is dense, and also $N\le3h$. If $Q\le N/3$ apply
Theorem~\ref{th:qthreshold} with $q=Q$. If $Q>N/3$ take
$q=\lceil N/3\rceil$ when it is at least $e$ and $q=e$ otherwise.
The latter case concerns only bounded $D$. For $r\ge3$ use the
unrestricted lower bound and the fixed-fibre upper bound.
\end{proof}

For example, on a surface a cap of one sixth of the number of
sections, rounded down, has generic cost $5N/12+O_{X,L}(D)$.
In contrast, for a fourfold the leading cost with exactly
$q=\lfloor N/10\rfloor$ sites is
\[
                        \frac{N}{10}+\frac{N}{16}
                       =\frac{13}{80}N
\]
up to $O_{X,L}(D^3)$. Restriction to \emph{at most} that many
sites has leading cost $N/8$. The difference arises because extra
length can be placed at the same few points more efficiently than
it can be spent prescribing many distinct sites.

\section[Near equality]{Local structure near the generic minimum}
\label{sec:efficient}

The upper bounds for parameter spaces give information on every
near-minimal witness of a general vector. We will distinguish the
embedding dimensions of its local factors. The following calculation
accounts for the cost of placing a smaller-dimensional local scheme
inside a higher-dimensional smooth ambient space.

\subsection{The embedding dimension of a punctual quotient}

For $h\ge2$ and $1\le s\le r$ write $g_{r,s}(h)$ for the
dimension of the locus defining $g_r(h)$ with local quotient of
embedding dimension exactly $s$. An empty locus has dimension
$-\infty$. We use $g_1(h)=0$, since the one-variable quotient of a
fixed length is unique.

\begin{lemma}\label{lem:edim}
One has
\[
                 g_{r,s}(h)\le g_s(h)+(r-s)(h-1).
\]
More precisely the right side with $g_s(h)$ replaced by
$g_{s,s}(h)$ is an equality on nonempty loci.
\end{lemma}
\begin{proof}
For a quotient $B$ of $T_{r,h}$ of embedding dimension $s$, a
subset of $s$ coordinate variables maps to a basis of
$\mm_B/\mm_B^2$. There are finitely many choices. Fix one such
subset and relabel it as the first $s$ coordinates. They generate
the quotient as a $k$-algebra by nilpotence. Restricting the
surjection to these coordinates specifies an ideal of $T_{s,h}$
with Gorenstein quotient $B$ of embedding dimension $s$. For that
ideal the other $r-s$ coordinates may be sent independently to
arbitrary elements of $\mm_B$. The condition on total degree is
automatic since $\mm_B^h=0$. This gives $(r-s)(h-1)$ parameters.

In families one takes the kernel of the residue map on the
universal quotient over the reduced parameter space for the first
$s$ variables. It is a rank-$(h-1)$ vector bundle. The choices of
the additional elements give a morphism from the indicated direct
sum of this bundle to the punctual locus, by taking the kernel of
the extended surjection. Distinct choices give distinct ideals
since the images of the first $s$ coordinates already generate
the quotient. The family covers exactly the specified coordinate
chart on geometric points. Taking the maximum over the finitely
many coordinate choices gives the dimension formula.
\end{proof}

For $s<r$, set $b_s=2^{s-1}$. The length-one case need not be
assigned an embedding dimension in the following comparisons,
because its excess length $h-1$ vanishes. Applying
Lemma~\ref{lem:edim} gives
\begin{equation}\label{eq:edim}
                 g_{r,s}(h)\le (b_s-1+r-s)(h-1).
\end{equation}
If $r\ge3$, the loss relative to $(b-1)(h-1)$ is at least
\[
            \eta_r(h-1),\qquad
            \eta_r=2^{r-2}-1>0.
\]
Indeed the quantity $b_s+r-s$ is nondecreasing for $s\ge1$,
since its successive difference is $2^{s-1}-1\ge0$.
Its largest value for $s<r$ is $2^{r-2}+1$.

\begin{corollary}\label{cor:fullpunctual}
For $r\ge3$, every component of maximal dimension of the punctual
Gorenstein locus at sufficiently large length has general embedding
dimension $r$.
\end{corollary}
\begin{proof}
The lower estimate in Theorem~\ref{th:punctual} exceeds
$(b-1-\eta_r)(h-1)$ for all sufficiently large $h$. The union
of the lower embedding dimension strata has dimension at most the
latter quantity by \eqref{eq:edim}. Its closure therefore contains
no component of maximal dimension.
\end{proof}

\subsection{Local algebras in minimal witnesses}

A scheme supporting a vector will be called minimal by inclusion
if no proper subscheme supports that vector in its linear span.
A minimum-length scheme is minimal by inclusion. A scheme minimal
by inclusion for a nonzero vector is Gorenstein by the proof of
Lemma~\ref{lem:reduce}. There is a distinction between this minimality and linear
independence. If the map in \eqref{eq:span} has a kernel element
nonzero on a local socle, one could add a scalar multiple to a
representative so as to annihilate that socle. This would give a
smaller subscheme by \eqref{eq:pair}. This argument gives no such
conclusion for a kernel element vanishing on every local socle.
Accordingly the dimension bound below uses only an upper bound by
the length for the dimension of the span.

\begin{theorem}\label{th:near}
For $r\ge3$ and fixed $D$, a nonempty Zariski open set of target
vectors has the following property. For every inclusion-minimal
witness of length $h\le N$, write $q$ for the number of support
points and $h_i,s_i$ for the local lengths and embedding dimensions.
Set
\[
                   T=\sum_{s_i<r}(h_i-1).
\]
Then
\begin{equation}\label{eq:near}
           (b-r-1)q+\eta_r T\le bh-N .
\end{equation}
In particular for $r\ge4$, every minimum-length witness of a
general vector has
\[
           q=O_{X,L}(D^{r-1}),\qquad
           \sum_{s_i<r}h_i=O_{X,L}(D^{r-1}).
\]
For $r=3$ the assertion for $T$ remains true.
\end{theorem}
\begin{proof}
Fix the discrete data of such a scheme. Modify
\eqref{eq:partition} by using the embedding dimension loci, and
add the length to count possible linear functionals. By
\eqref{eq:edim} the affine image has dimension at most
\[
              rq+(b-1)(h-q)-\eta_r T+h
                  =bh-(b-r-1)q-\eta_r T.
\]
The length-one terms fit this formula with $s_i=0$ and no extra
cost. For fixed $D$ only finitely many lists occur when $h\le N$.
Remove from the ambient vector space the closures for all lists
whose upper bound is less than $N$. The resulting open is
nonempty, and \eqref{eq:near} holds there. A minimum-length
witness has $h\le N$ by a spanning set of point evaluations and
$h\le N/b+O_{X,L}(D^{r-1})$ by Proposition~\ref{prop:fixed}.
When $r\ge4$ both coefficients on the left are positive, and
$\sum_{s_i<r}h_i\le T+q$. When $r=3$ the coefficient of $q$
vanishes but $\eta_r>0$.
\end{proof}

\subsection{Smoothable witnesses}

If $Z$ is a limit of reduced schemes of the same length, every
vector in its span belongs to the ordinary secant cone of that
length by the continuity argument in Proposition~\ref{prop:surfaces}.
For $r\ge4$ the difference between $N/(r+1)$ and $N/b$ is a
positive multiple of $N$. Thus for sufficiently large $D$ no
minimum-length witness for a general vector is smoothable.
The following refinement controls the amount of length that
can be carried by smoothable pieces.

\begin{proposition}\label{prop:smoothmass}
Let $r\ge4$. For a general vector and any minimum-length witness,
the sum of the lengths of its local factors which are smoothable
inside $X$ is $O_{X,L}(D^{r-1})$.
\end{proposition}
\begin{proof}
Suppose the sum of these lengths is $p$ and the witness length
is $h$. Each vector supplied by the smoothable pieces lies in
the ordinary secant cone of the corresponding length. Sums of
these vectors belong to $\Sigma_D(p)$, since addition is
continuous and sums of reduced representations of total length
$p$ lie there. The other pieces contribute a vector of cactus
rank at most $h-p$. We use $\Sigma_D(0)=\CC_D(0)=\{0\}$. The
closure of the sum has dimension at most
\[
                (r+1)p+b(h-p)=bh-(b-r-1)p .
\]
For a general vector the right side must be at least $N$, by
excluding finitely many lower-dimensional images for $h\le N$.
Apply the upper bound on $h$ and $b-r-1>0$.
\end{proof}

Together these estimates imply that for $r\ge4$ nearly all the
length of a minimum witness for a general vector is carried by
nonsmoothable local factors of full embedding dimension. They do
not impose uniqueness or a prescribed number of such factors.

\section[Extensions]{Ample line bundles and incomplete systems}
\label{sec:extensions}

\subsection{Fixed twists and ample line bundles}

The local upper bounds require only smoothness. The global
construction uses a very ample sheaf to provide the finite projection.
The sheaf giving the embedding may be different.

\begin{theorem}\label{th:ample}
Let $A$ be ample on a smooth integral projective $r$-fold $X$,
$r\ge2$, and let $M$ be an invertible sheaf. Use the complete
embeddings by $M\otimes A^D$ for sufficiently large $D$, with
$N=h^0(X,M\otimes A^D)$. Fix any positive integer $l$ with $A^l$
very ample and put $e'=(A^l)^r$ as an intersection number.
Then the conclusions of Theorems~\ref{th:rank}, \ref{th:profile}
and \ref{th:qthreshold} hold with $e'$ in place of $e$, with
constants depending on $X,A,M,l$. One set of $e'$ support points
works for all sufficiently large $D$.
\end{theorem}

\begin{proof}
Put $L=A^l$ and write $D=ld+j$ with $0\le j<l$. For each residue
class, $M\otimes A^D=(M\otimes A^j)\otimes L^d$. Use a single
finite projection arising from $L$ and the coherent sheaves
$f_*(M\otimes A^j)$ on the base, of common rank $e'$. The
observation at the end of Section~\ref{sec:projection} gives a
common open $U$ and a uniform shift $c$ in the comparison maps.
A single fibre in $U$ is used for every residue class. All the
local cost calculations apply to any line bundle since the
restrictions to finite local schemes are trivial. The estimates
in Sections~\ref{sec:fixed}--\ref{sec:thresholds} therefore apply
with polynomial degree $d$ and the given dimension of sections.
As $d\le D$ this gives the required errors. Eventual very ampleness
follows from ampleness of $A$.
\end{proof}

The prescribed minimum value of $q$ is a feature of this particular
method. Raising a polarization to a power before applying it may
increase the size of the chosen fibre, even when the original
polarization was already very ample.

\subsection{Losing a prescribed number of sections}

Let $V'_D\subset V_D$ be a linear system which gives an embedding
of $X$ and put
\[
               N'_D=\dim V'_D,\qquad \delta_D=N_D-N'_D .
\]
The associated projection on the affine dual spaces is surjective.
All the assertions below are uniform over the choice of $V'_D$
once $\delta_D$ is known. Denote the cactus loci for this system by
$\CC'_D(h,q)$ and $\CC'_D(h)$.

\begin{proposition}\label{prop:subsystem}
For $e\le q\le h$ one has
\begin{align*}
 0&\le \min\{N'_D,b(h-q)+(r+1)q\}-\dim\CC'_D(h,q)\\
  &\le C_{X,L}D^{r-1}+\delta_D .
\end{align*}
The analogous result holds for $\CC'_D(h)$ with $ah$ in place of
$b(h-q)+(r+1)q$. The generic cactus rank $R'_D$ satisfies
\[
      \lceil N'_D/a\rceil\le R'_D
             \le N'_D/a+\delta_D/a+O_{X,L}(D^{r-1}).
\]
Every target has a representation on the same fibre $F$ of cost
at most $N'_D/b+\delta_D/b+O_{X,L}(D^{r-1})$.
\end{proposition}
\begin{proof}
Write $\pi:V_D\dual\to(V'_D)\dual$ for the projection. For any
finite $Z\subset X$, the image $\pi(\Span_D(Z))$ is exactly its
span for the smaller system, by composition of the two restriction
maps. Thus
\[
                    \CC'_D(h,q)=
                     \overline{\pi(\CC_D(h,q))}
\]
by continuity, and likewise for arbitrary support. Each fibre of
$\pi$ has dimension $\delta_D$, so the dimension decreases by at
most this amount. The upper bounds on dimension from
Proposition~\ref{prop:dimupper} hold unchanged with the new
ambient dimension. Combining these bounds proves the first two
statements.

The projection of a dense family of actual representations is
dense and constructible. Hence $R'_D\le R_D$. For the assertion
about every target, choose any lift in $V_D\dual$ and project its
fixed-fibre representation. Replacing $N_D$ by $N'_D+\delta_D$
gives both estimates.
\end{proof}

In particular for $\delta_D=o(D^r)$ the same leading constants
hold for generic cactus rank and, when $r\ge3$, maximum cactus
rank. The sharper error $O(D^{r-1})$ is preserved if
$\delta_D=O(D^{r-1})$. This gives a direct measure of stability
under linear projections which are embeddings on $X$. There is
no condition of genericity on the centre.

\subsection{An example with a fixed divisor}

Let $Y\subset X$ be a fixed effective Cartier divisor. Suppose
$V'_D$ contains all sections of $L^D(-Y)$ as a subspace of $V_D$,
and that $V'_D$ embeds $X$. The restriction sequence gives
\[
                 \delta_D\le h^0(Y,L^D|_Y)=O_{X,L,Y}(D^{r-1}).
\]
The last bound follows from the Hilbert polynomial of the
projective scheme $Y$ and Serre vanishing. Thus arbitrary
linear conditions on the restriction to $Y$ preserve the error
order under the embedding hypothesis. For example take the sum
of $H^0(X,L^D(-Y))$ and a subspace whose restriction to $Y$
defines a closed immersion there. To avoid a separation issue at
nonreduced divisors, one can simply choose an auxiliary subsystem
already known to embed $X$. The proposition applies to any such
choice.

\section[Veronese examples]{Veronese embeddings and finite bounds}
\label{sec:veronese}

Take $X=\PP^r$ and $L=\OO(1)$. In this case $e=1$, the projection
can be the identity and $c=0$. Write $N=\binom{D+r}{r}$. We use
the dual of the homogeneous polynomial space, so the formulation
works with divided powers in small characteristic. The identification
with ordinary homogeneous forms by the usual differential pairing
is valid in characteristic zero or when the characteristic exceeds
$D$. See \cite{BBM,BBCM} for the relation between spaces of
functionals, moment matrices and symmetric tensor ranks.

\subsection{One prescribed point}

Fix any point $p$ of projective space. Every homogeneous linear
functional in degree $D$ identifies in the affine chart at $p$
with a linear functional on polynomials of total degree at most
$D$. The Taylor space of parameter $D+1$ is exactly this space of
polynomials. Thus the bound $B_r(D)$ is available without any
degree shift. In particular
\begin{equation}\label{eq:ver}
 \max_v\crk_D(v)\le
 \begin{cases}
  \displaystyle\binom{t+r-1}{r}+\binom{t+r}{r}, & D=2t,\\[4pt]
  \displaystyle 2\binom{t+r}{r},& D=2t+1.
 \end{cases}
\end{equation}
The same upper bound holds if every witness is required to be at
$p$. This recovers the local inverse-system estimate of
\cite{BR} in the present notation. We can compare it directly to
the dimension bound. For a general vector and schemes supported
at this point, if the length is $h$ then
\[
                        N\le bh-(b-1).
\]
Hence the generic length with this fixed support is at least
$\lceil(N+b-1)/b\rceil$. The difference between this lower
bound and \eqref{eq:ver} is $O_r(D^{r-1})$ uniformly at the point.
For any $h\ge1$ the largest $t$ with $c_t\le h$ and $2t\le D$
gives a linear space of dimension $S_t$ in the actual union of
spans at $p$.

\subsection{One more constraint on the witness}

The even and odd upper bounds in \eqref{eq:ver} are exact for a
larger degree of control on the scheme. Require the scheme at $p$
to lie in the jet of parameter $D+1$ there. This condition forbids
improving a low-degree functional by assigning nonzero moments in
higher degrees.

\begin{proposition}\label{prop:canonical}
For this additional restriction the least possible length for a
nonzero vector is the rank of the multiplication pairing of its
corresponding functional on $T_{r,D+1}$. The unique scheme of
minimum length within this jet is defined by its pairing radical.
For a general vector the length is exactly $B_r(D)$.
\end{proposition}
\begin{proof}
The degree-$D$ complete system maps isomorphically onto the
sections on the jet. Thus there is exactly one lifted functional
$\lambda$ on the jet algebra, after trivializing the line bundle.
A scheme inside the jet is specified by an ideal $I$ of that
algebra. Its span contains the functional precisely when
$I\subset\ker\lambda$, equivalently $I\subset I_\lambda$.
This proves the first two assertions by the largest-ideal
property. Uniqueness refers to subschemes of this specified jet.

For $D=2t$ with $t\ge1$ maximal rank is attained on a dense open
by Proposition~\ref{prop:tail} with $j=0$. For $D=2t+1$, the
pairing of the degrees at most $t$ with the degrees greater than
$t$ has full rank on the former space for a general functional.
Indeed for each $0\le i\le t$ pair $P_i$ with $P_{2t+1-i}$.
Use the proof of Lemma~\ref{lem:eval} in total degree $2t+1$ to
make all these pairings simultaneously of rank $p_i$. Ordering
the complementary degrees in reverse order makes the required
minor triangular by blocks. The high directions are mutually
orthogonal, so pairing the low space with the selected high
directions gives rank at least $2H_{t+1}$. Lemma~\ref{lem:localrank}
gives the reverse bound. This includes $D=1$.
\end{proof}

The condition of containment in the jet cannot simply be removed
from the uniqueness conclusion. For example, in degree one a
nonzero vector with a nonzero first-order part at $p$ requires
length two in the jet, by the proposition. Without any prescribed
support it is a point of the original projective space and needs
length one. This also illustrates why our lower bound on generic
cactus rank counts every possible length-$h$ Gorenstein quotient,
including those not contained in a convenient order of jets.

\subsection{Explicit balanced estimates}

From the expressions in \eqref{eq:ver} one can read the first
error coefficient of this particular construction. Let $r\ge2$
be fixed. In even degree,
\begin{align*}
 B_r(2t)&=\frac{2t^r+r^2t^{r-1}}{r!}+O_r((t+1)^{r-2}),\\
 \frac1b\binom{2t+r}{r}
    &=\frac{2t^r+\frac{r(r+1)}2t^{r-1}}{r!}
                        +O_r((t+1)^{r-2}).
\end{align*}
In odd degree the respective coefficients of $t^{r-1}/r!$ are
$r(r+1)$ and $r(r+3)/2$. Both differences are $r(r-1)/2$.
Consequently
\begin{equation}\label{eq:second}
          B_r(D)=\frac{N}{b}+
            \frac{D^{r-1}}{2^r(r-2)!}+O_r((D+1)^{r-2}).
\end{equation}
The expansion follows by summing the linear shifts of the factors
in each binomial polynomial. The coefficient in \eqref{eq:second}
measures the cost of the chosen Taylor construction. The dimension
upper bound does not prove this coefficient for the unrestricted
maximum.

For four-dimensional projective space this gives upper cost
$N/8+D^3/32+O(D^2)$, whereas the generic ordinary rank is
$\lceil N/5\rceil$ for large $D$. For a projective plane the
leading cost at a fixed point is $N/2$, with an additional
$D/4+O(1)$ in the construction, and the generic rank allowing
motion is $\lceil N/3\rceil$. These two cases exhibit the change
of dominant contribution predicted by the dimension formula.

\section[Consequences]{Products and finite estimates}
\label{sec:examples}

\subsection{A Segre--Veronese ray}

Fix positive integers $r_1,\ldots,r_j$ and $a_1,\ldots,a_j$ and take
\[
        X=\prod_{i=1}^j\PP^{r_i},\qquad
        L=\OO(a_1,\ldots,a_j),\qquad
        r=\sum_i r_i\ge2 .
\]
The number of sections and the degree are
\[
    N=\prod_{i=1}^j\binom{Da_i+r_i}{r_i},\qquad
    e=\frac{r!}{\prod_i r_i!}\prod_i a_i^{r_i}.
\]
These follow respectively by taking the product of the homogeneous
monomial bases and by expanding the $r$th power of the sum of the
weighted hyperplane classes. The scheme in the definition of cactus
rank lives on the product itself. It need not be a product of schemes
on the factors.

\begin{corollary}\label{cor:SV}
For $r\ge3$ the generic and maximum cactus ranks of the corresponding
Segre--Veronese embedding in multidegree $(Da_1,\ldots,Da_j)$ are
both
\[
         \frac{D^r}{2^{r-1}}\prod_i\frac{a_i^{r_i}}{r_i!}
                              +O(D^{r-1}).
\]
For $r=2$ the generic value has denominator three instead of two
in this formula. In all cases the maximum with support restricted to
one fixed set of $e$ points has the leading expression with
denominator $2^{r-1}$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:rank} with the preceding $N$ and use the
fixed-support lower bound of Proposition~\ref{prop:dimupper}.
\end{proof}

For the product of four projective lines in multidegree $(D,D,D,D)$
this gives
\[
       N=(D+1)^4,\qquad e=24,\qquad
       \max_v\crk_D(v)=\frac{(D+1)^4}{8}+O(D^3).
\]
The 24 support sites are chosen together by a projection of the
product. Their purpose is to achieve a leading term depending on
the total dimension $r$, independently of the distribution of
dimensions among factors. This complements upper bounds obtained
by working in separate multihomogeneous degree blocks
\cite{BBG}. The error constant here may depend on the fixed
polarization. We do not claim uniformity over all rays through a
varying sequence of polarizations.

\subsection{A finite criterion for a dimension target}

The projection proof also supplies finite bounds without taking a
limit. Suppose one has a comparison \eqref{eq:sandwich} with a
given shift $c$. Fix $D\ge c$ and $e\le q\le h$. Write $d=D-c$.
For any $t\ge0$ satisfying
\[
                   2t\le d,\qquad e(c_t-1)\le h-q,
\]
put $s=2t+1$. The number of whole translates used in the proof may
be written as the exact finite count
\begin{equation}\label{eq:exacttiles}
     B(s,d)=
        \#\left\{\alpha\in\NN^r:
             s\le|\alpha|\le d-1,\
             \sum_{i=1}^r i\alpha_i\equiv0\pmod{r+1}\right\}.
\end{equation}
Indeed the centre itself belongs to its translate, and the other
points have total degree one higher. In particular, if
\[
        e H_s+(r+1)\min\{q-e,eB(s,d)\}\ge u,
\]
then the dimension of $\CC_D(h,q)$ is at least $u$.
This is Lemma~\ref{lem:combined} with the same proof for an
arbitrary admissible $t$.

There is also a sufficient condition for an actual generic
representation rather than just a dimension bound. Put
\[
     m=\min\{q-e,eB(s,d)\},\qquad
     \nu=N-eH_s-(r+1)m.
\]
If $\nu\le q-e-m$, then $R_D(q)\le h$. Indeed $\nu$ is nonnegative
by interpolation and is the missing dimension of the combined
space. Add $\nu$ independent point evaluations as in the proof of
Theorem~\ref{th:qthreshold}, then complete the support and length.
The criterion makes clear when the missing directions can be
supplied without increasing the available number of support sites.

\subsection{A consequence for linear subspaces of low cactus rank}

Let $A_D(h)$ be the greatest dimension of a vector subspace of
$V_D\dual$ all of whose vectors have cactus rank at most $h$.
The subspace here is allowed to vary with $h$ and $D$. The
representing scheme may vary even inside one such subspace.

\begin{corollary}\label{cor:linear}
For $r\ge3$ one has
\[
             A_D(h)=\min\{N,bh\}+O_{X,L}(D^{r-1})
                          \qquad(h\ge1).
\]
The subspace giving the lower bound can be chosen with all
representations supported on $F$. For $r=2$ the same estimate
holds for the maximum subspace dimension subject to that support
restriction.
\end{corollary}
\begin{proof}
The upper estimate for $r\ge3$ is the dimension estimate for
the entire union of spans. The fixed-site upper bound in
Proposition~\ref{prop:dimupper} works for all $r$. The subspaces
in Corollary~\ref{cor:fixed} give both lower estimates.
\end{proof}

This assertion is stronger than the existence of a subspace in
the border locus. The representation of each vector comes from
the rank of an actual local multiplication pairing. By contrast,
a general argument expressing an arbitrary vector as a difference
of two general vectors, as in the method of \cite{BT}, would only
give twice a generic rank bound. It would not produce the prescribed
finite support used here.

\subsection{Questions suggested by the estimates}

There are several distinct errors in the proof, and they lead to
different questions.
\begin{enumerate}
\item Can the order $h^{1-1/r}$ in the lower estimate for $g_r(h)$
be improved? The gap between successive compressed lengths has
this order. The extra pure power supplies an exact length but uses
no free parameter in most of those extra degrees. The estimate for
$r=2$ is exact by a different family.
\item Which polarized varieties admit the maximum-rank construction
on fewer than $e$ fixed points at the same asymptotic cost?
A single-point Taylor argument suffices on projective space. The
general comparison uses all the sheets of a finite projection.
\item When $r=2$, is the maximum cactus rank asymptotic to $N/3$,
or is the generic constant insufficient for exceptional targets?
The gap remaining here is between $N/3$ and $N/2$ to leading order.
The equality of the two border loci in
Proposition~\ref{prop:surfaces} only answers the closure question.
\item For $r\ge4$, what is the second term in the maximum rank
for projective space? Formula~\eqref{eq:second} gives the cost of the construction
using one jet. A matching lower estimate would have to allow
multiple support points and higher local orders.
\end{enumerate}

\phantomsection

\end{document}